\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,69,94}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\hypersetup{pdftitle={Involutions and the full shift on a prime alphabet},pdfauthor={Research draft, second revision}}
\title{\textbf{Involutions and the full shift\\on a prime alphabet}}
\author{Research draft, second revision}
\date{December 31, 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $p$ be prime and let $\sigma$ be the two-sided full shift on
$p$ symbols. We give a proposed proof that every automorphism
is a power of $\sigma$ times a finite product of involutions
commuting with $\sigma$. We first remove short periodic orbits
while retaining a uniform entropy gap. An inert automorphism on
the remaining system is represented by a loop of changes of a graph
with integer edge lengths. We contract its two multiplier words
using algebraic $K$-theory and a weighted approximation argument.
A graph with three copies of each vertex realizes the contraction
by positive moves. Cutting at marked vertices and removing
one-way connectors then recovers the original class.
\end{abstract}

\section{The prime alphabet problem}
Fix a prime $p$, let $\mathcal A=\{0,\ldots,p-1\}$,
$X=\mathcal A^{\mathbb Z}$ and $(\sigma x)_i=x_{i+1}$.
Write $G=\operatorname{Aut}(X,\sigma)$ for the group of
homeomorphisms commuting with $\sigma$. For any two-sided shift of
finite type $Z$, let $\mathcal I(Z)$ denote the kernel of the
dimension representation. Its elements are called inert. Put
\[
 \mathcal J(Z)=\langle s\in\mathcal I(Z):s^2=1\rangle .
\]
Conjugacy transports both subgroups. We use ordinary automorphism
groups throughout.

\begin{theorem}\label{thm:full}
For every prime $p$ one has $\mathcal I(X)=\mathcal J(X)$.
Equivalently, for every $f\in G$ there exist $m\in\mathbb Z$ and
involutions $s_1,\ldots,s_b\in G$ such that
\[
                   f=\sigma^m s_1\cdots s_b .
\]
\end{theorem}

The ordered dimension group of $X$ is $\mathbb Z[1/p]$ with its
usual order, by the one-vertex presentation with $p$ loops
\cite{Krieger}, \cite[Proposition 2.4]{HKS}. Its order automorphisms are the positive units,
which are exactly $p^{\mathbb Z}$ since $p$ is prime. The shift acts
by a generator, and every torsion element acts trivially. Since
the shift is central we have
\[
 G=\langle\sigma\rangle\times\mathcal I(X).
\]
This proves the equivalence in the theorem and gives uniqueness
of $m$. The remaining task is to kill each class in
$\mathcal I(X)/\mathcal J(X)$. We do not assume this quotient
is abelian.

Write $\mathcal T(X)$ for the subgroup generated by the elements
of finite order in $G$. The inclusions
$\mathcal J(X)\subseteq\mathcal T(X)\subseteq\mathcal I(X)$
show that Theorem~\ref{thm:full} would also give
\[
 \mathcal I(X)/\mathcal T(X)=1,\qquad
 G/\mathcal T(X)\simeq\mathbb Z .
\]
In particular it would kill the entire residual quotient,
including its abelianization. Primality enters in identifying the
dimension image with the group generated by the shift.

\subsection*{Context and scope}
For $p=2$ this is the conjecture of F.~Rhodes recorded by
Boyle, Lind and Rudolph \cite[Conjecture 6.11]{BLR}. Their
Question~6.10 asks about generation of the dimension kernel by
finite-order elements for mixing shifts of finite type. For the
history and variants, see Boyle \cite[Section 22]{Open} and
Boyle and Schmieding \cite[Sections 7.6--7.8]{BS}.
The distinctions between the following statements matter here.

\begin{itemize}
\item \emph{Finite subsystems.}
Boyle and Krieger \cite{BK87} studied the action on periodic
orbits. Boyle and Fiebig \cite{BF} treated the actions coming
from inert elements of finite order. Kim, Roush and Wagoner
\cite{KRW97,KRW} characterized the restrictions of inert
automorphisms and exhibited a mixing shift for which finite-order
generation fails. We use the necessary sign--gyration condition.
We will also need bounds on how far the local rules implementing
periodic corrections can look.
\item \emph{Simple automorphisms.}
Permutations of parallel edges, transported by conjugacy, are
simple automorphisms in the sense of Nasu \cite{Nasu,BNS}.
Kim and Roush \cite{KR91} gave an obstruction to generation by
these maps for general shifts of finite type. We use parallel
edge permutations and more general involutions. We make no claim
here about generation by simple automorphisms.
\item \emph{Passing to powers.}
Wagoner's theorem \cite{Wag90}, as in \cite[Theorem 2.6]{HKS}, and Boyle's construction
\cite{Boyle88} allow factorizations after passing to a large
power of the shift. Hartman, Kra and Schmieding \cite{HKS} and
Salo \cite{Salo} study the union of the centralizers of these
powers. Here all the involutions in the conclusion must commute
with the single step $\sigma$. The auxiliary matrices below may
grow in size, while one unit of time always means one original
shift step.
\end{itemize}

The graph argument uses the relation between conjugacies and
matrix moves developed by Williams, Wagoner and others
\cite{Williams,Wag87,Wag99,BS}. Polynomial matrices encode
paths of variable lengths. The algebraic contraction and the
subsequent realization by positive moves have separate purposes.
Equality of the two end matrices alone would give no information
about the class of the automorphism induced by a loop.

\subsection*{Organization}

The short-period argument in Sections 2--6 produces an action
$g_M$ on a smaller shift $Y_M$. We need both the successive restrictions at cuts and the bounds in
Proposition~\ref{polynomial-surgery}. Section~\ref{sec:compatible}
explains how one measures its class back in the full shift.
Sections~\ref{sec:stabilizer} and \ref{sec:sparse-path} give two
polynomial matrix words with product identity on each side and
exponentially small weighted path counts. The algebraic and metric
arguments in Sections~\ref{sec:volodin}--\ref{sec:weights-application}
produce a finite contraction with uniform control over every word
appearing in it. The metric argument uses the approximation idea of
Bilich, Brix, Bruce and Dor-On \cite[Section 10]{BBBD}.
The essential bound for the return to dynamics is
\eqref{eq:app-final}. Sections~\ref{sec:balanced} and
\ref{sec:two-sided} translate this contraction into a product of
involutions on an enlarged graph and identify the class of its
restriction. The entropy and periodic point estimates are checked
at the end. The parameter $M$ need only be chosen sufficiently
large once for the given automorphism.

\subsection*{A shorter route through the matrix argument}
Theorem~\ref{thm:volodin} is a model result with one lower bound on
all degrees. The application can be read without its separate
rank estimate. From Section~\ref{sec:volodin}, take the presentation,
Lemma~\ref{lem:vol-relative}, the transfer calculation of
Lemma~\ref{lem:vol-transfer}, and the description of the relative
group in the calculation with doubles just before Proposition~\ref{prop:vol-deep}.
Use these for Proposition~\ref{prop:sparse}. For the metric part,
use the sliding argument of Lemma~\ref{lem:vol-slide} and read
from the definition of the approximations in Section 10.3 through
the comparison in Section 10.4 with the estimates of
Section~\ref{sec:weighted}. In particular the scalar rounding
estimate \eqref{eq:vol-round} is replaced by \eqref{eq:w-round}.
Only the supported and weighted results enter
Proposition~\ref{prop:weights-application}.

\subsection*{Why two enlargements of the graph are useful}
The proof must retain information about the given automorphism
even after its action on periodic points through any fixed bound
has been removed. The following description separates the two
places where controlling the size of a graph matters.

First take a presentation by vertices at widely spaced cuts.
An edge of length $a$ records $a$ units of the original time.
The matrix $A(t)$ counts edges by length. Grouping an edge with
its successors acts on $I-A$ by elementary multiplication from
the left, and grouping with predecessors acts from the right.
For an inert action the two total products can be made identity
matrices. A purely algebraic contraction of either word could
pass through matrices with arbitrarily large coefficients in
low degrees. We encode which entries are allowed at which degrees
using a separate graph of paths. Its extra vertices are initially
blank in the dynamical presentation. This separates short allowed
paths from the long paths needed for a return to their starting
vertices. The return counts control the error when integer
matrices are used to approximate the contraction. The result
is a polynomial bound $B$ valid simultaneously for every stage
of both contractions, with
\[
          \sum_{j\ge1}\operatorname{tr}(B(\zeta)^j)=o(1)
          \qquad\text{for a fixed }\zeta>1/p .
\]
The estimate survives replacing $B$ by any fixed polynomial in
$B$ with nonnegative integer coefficients and no constant term.

The second enlargement supplies actual edges for the signed
elementary operations. With three copies of each vertex we can
make the extra edges cancel algebraically in the two directions
used by the lifted matrices. We can also allow enough edges for
every local interchange by a fixed polynomial in $B$. The extra
edges that would obscure the original dynamics are put through
marked vertices. Their incoming and outgoing paths can be
permuted separately throughout the original loop. On removing
the marks, the original system remains between two systems on
which the action is trivial, with all connections directed
from left to right. The trace estimate lets this entire construction
fit back inside $X$. This is where one uses both the
uniform entropy gap and the removal of short periods.

\clearpage
\setcounter{tocdepth}{1}
\tableofcontents

\section{Removing short periods}
Let $X_N$ denote the subshift of $X$ obtained by forbidding $0^N$.
A visit to a marked vertex in a graph presentation specifies a
cut, labeled by that vertex. A map splits at the cuts if it
preserves their positions and labels, and the output on either side
of each cut depends only on the input on that side and the label.
We require this of the inverse as well. Each inclusion below is an
inclusion of shifts of finite type.

\begin{theorem}\label{main}
For $f\in\mathcal I(X)$ there exists a fixed $N\ge4$ with the
following property. For each $M\ge1$ we can form two successive
restrictions
\[
 (X,f)\ \longrightarrow\ (X_N,u)\ \longrightarrow\ (Y_M,g_M)
\]
with $u\in\mathcal I(X_N)$ fixed, $Y_M\subset X_N$ nonempty,
$g_M\in\mathcal I(Y_M)$, and no points of period at most $M$
in $Y_M$. At each arrow we first compose on the left with a
product of inert involutions of the current system. The resulting
map splits at marked vertices in a higher block presentation.
The next system is obtained by forbidding these vertices and
restricting this map.
\end{theorem}

The important consequences are a uniform growth bound
$|\mathcal L_n(Y_M)|\le C\lambda^n$ with $\lambda<p$ and a
way to keep track of the original class. Here $\mathcal L_n$
denotes the set of occurring words of length $n$. The growth
bound follows from $Y_M\subset X_N$ and the Perron calculation
below. We will prove that the class of $g_M$ maps to that
of $f$ by a map defined using the inclusions, even when the
intermediate shift is reducible. We prove this in
Section~\ref{sec:compatible}.

\section{Endpoint adjustment}\label{sec:adjust}
Use a one-step vertex presentation with zero-one adjacency matrix
$A$ for $Z=X$ or $X_N$. We require that $Z$ be mixing, that no
root of unity be an eigenvalue of $A$, and that involutions of
$Z$ be inert. For $X$ this follows from the matrix of all ones
and the dimension calculation in the introduction.

For $X_N$ take one state for each nonzero letter and states
$z_i$ for runs of exactly $i$ zeros ending at the current site,
$1\le i<N$. Each state has an edge to every nonzero letter.
The zero transition goes from a nonzero letter to $z_1$, and
from $z_i$ to $z_{i+1}$ when $i<N-1$. This graph is mixing.
The original coordinates and these vertex coordinates determine
one another by codes of radius at most $N$.
Put $d=p-1$. Since the rows at the nonzero symbols agree, the
image of $A$ on columns lies in the subspace on which their
coordinates have a common value $v_0$. Writing $v_i$ for the
coordinate at $z_i$, the induced map on this $N$-dimensional
subspace is
\[
 (v_0,\ldots,v_{N-1})\longmapsto
 (d v_0+v_1,\ldots,d v_0+v_{N-1},d v_0).
\]
Its characteristic polynomial is
\[
 h(t)=t^N-d(t^{N-1}+\cdots+1),\qquad
 (t-1)h(t)=t^N(t-p)+d.
\]
Thus $\det(tI-A)=t^{p-2}h(t)$. The equation $|p-t|=d$
on $|t|=1$ forces $t=1$, and $h(1)=1-Nd\ne0$. On circles
$|t|=\rho$ just above one we have $\rho^N(p-\rho)>d$,
since the derivative at one is $Nd-1>0$.
Rouch\'e's theorem applied to $(t-1)h(t)$ gives $N$ roots inside
each such circle. Consequently $h$ has exactly one root outside
the closed unit disk, namely the Perron root $\lambda\in(1,p)$.
Any nontrivial monic integral factorization of $h$ would have a
nonconstant factor all of whose roots have modulus less than one.
Its constant coefficient would be a nonzero integer of modulus
less than one. This proves irreducibility over $\mathbb Q$.

In the rational dimension group the generalized zero eigenspace
disappears. The shift therefore acts irreducibly, since either the
matrix just computed or its inverse represents that action. An
involution commuting with it has only one nonzero rational
eigenspace and hence acts as $I$ or $-I$. Order preservation
excludes $-I$. The integral dimension group is torsion free, so
the involution is inert. Compare the zero-entropy criterion
in \cite[Corollary 3.9]{Schm}.

Let $P$ be a finite nonempty union of periodic orbits, with all phases included. Fix $B\ge2$ so large that two distinct points of $P$ disagree on every interval of length $B$ in at least one site. For $x$ agreeing with $z\in P$ eventually to the right, write
\[
 j_z(x)=\max\{i:x_i\ne z_i\},
\]
and for eventual agreement to the left define $i_z(x)$ by taking the minimum. Use the usual infinite values at $x=z$.
\begin{proposition}\label{adjust}
If $f\in\mathcal I(Z)$ fixes $P$ pointwise, one can compose it on the left by a product of involutions fixing $P$ pointwise to obtain a map $F$ preserving $j_z$ and $i_z$ on their respective domains, simultaneously for all $z\in P$.
\end{proposition}

\subsection{A counting convention}
In the notation of \cite[Section 6]{BLR} the past-ray convention
uses rows. We give the reflected convention and the equivalence of
the two kernels. We use the usual local description of conjugacies
by sliding block codes \cite{Hedlund,LM}.

A right ray specified from time $s$ at vertex $a$ represents $e_a$ at level $s$. Refining to time $s-1$ multiplies the column by $A$. Inertness gives equality for the vectors counting any finite disjoint union of specified rays and its inverse image, after refining both to a sufficiently early common time. This is the usual ray description of the dimension representation. An automorphism of common radius $r$ in the two directions pulls a specified ray from time $r$ back to a finite disjoint union of rays at time $0$. The inverse code determines the input from time $2r$ on. The possible initial $2r$ symbols are decided by a bounded prefix of the prescribed output. Thus for an inert map the counts $N(v)$ by initial vertex satisfy
\begin{equation}\label{inert}
 A^D N(v)=A^{D+r} e_w
\end{equation}
for each output ray $v$ starting at $w$, uniformly in $v$ by finiteness of the counting columns.

The reflected statement holds too. If $L(u)$ is the counting column for a prescribed left ray ending at time $-r$ at $a$, count bridges between that ray and a prescribed right ray starting at time $m+r$ at $w$. Bijectivity gives
\[
 L(u)^{\mathsf T}A^m N(v)=e_a^{\mathsf T}A^{m+2r}e_w .
\]
Substitute \eqref{inert} for $m\ge D$ and vary $w$. This gives the reflected assertion at delay $m+r$. These arguments work also for any essential finite graph with parallel edges, using edge rays and specifying their endpoint vertices.

\subsection{A lemma on trees}
Consider a finite set of roots with trees of finite paths, in which the ordered list of children and their colors depends only on the color of the parent. There may be countably many colors. A finite complete forest is obtained by expanding leaves, always including all children. A table pairs the leaves of two such forests bijectively by color. It acts on infinite paths by replacing prefixes and retaining the continuation. A swap exchanges two incomparable prefixes of the same color and fixes the complement.

\begin{lemma}\label{trees}
If the two forests have the same number of internal nodes of each color then the table is a product of swaps.
\end{lemma}
\begin{proof}
If the present forest is missing an internal node of the desired forest, take a shortest missing one $u$. It is a leaf of the present forest. Some internal node $v$ of its color in the present forest is not internal in the desired one. It cannot be an ancestor of $u$, and $u$ is a leaf, so they are incomparable. Exchange their subtrees by a swap. No common internal node is lost and $u$ becomes common. The counts are unchanged. After finitely many steps only a permutation of equally colored leaves remains.
\end{proof}

If $D_{ab}$ is the number of children of color $b$ at a node of color $a$, equality of the leaf counts implies that the difference $d$ of the row vectors of internal counts satisfies $dD=d$. This follows by counting all children and canceling the root counts. We will show that the colors used below admit no nonzero such vector of finite support.

\subsection{Constructing the two tables}
Describe each step with the periodic background on the left. First apply the ordinary construction in reversed coordinates to correct all $j_z$. Then apply the strengthened construction in the original coordinates to correct all $i_z$ while preserving every $j_z$. In each step $f$ denotes the current automorphism before the correction, with common radius $r$. In the strengthened step we thus assume $f$ preserves all $j_z$.

For each $z\in P$ compare
\[
 E_z=\{x:i_z(f^{-1}x)=0\},\qquad H_z=\{x:i_z(x)=0\},
\]
where the points are left asymptotic to $z$. We have $E_z=fH_z$. In $E_z$ the first mismatch lies between $-r$ and $r$, by locality in both directions. Both sets are finite unions of specified left rays, with arbitrary admissible futures. Their counts at a sufficiently late common terminal site $K$ are equal for each terminal vertex by inertness. In fact the counts agree for each terminal block of $B$ vertices, by taking equality at $K-B+1$ and refining. Use a single $K$ for all $z$, much larger than $B+2r$.

In the strengthened step we can also match the lengths of terminal agreement with every $w\in P$. For each $q\le K$ count the specified left rays through $K$ in either family which equal $w$ on $[q,K]$. Complete these rays with the future of $w$. They are now in bijection with points of the respective set right asymptotic to $w$ with $j_w<q$. The counts coincide because $f$ preserves that condition. For any given length these tests are disjoint or identical, and between lengths the sets are nested or disjoint. Together with the length-$B$ block counts they suffice to match the full list of agreement lengths. Indeed, take the tests of length at least $B$ and subtract the counts of maximal proper subcylinders in this collection from each cylinder count. Only finitely many nonempty tests arise, since the ray has a mismatch with $z$ and the other backgrounds disagree with $z$ within $B$ consecutive sites to the left of that mismatch.

Pair the rays by these rules, and translate the pairings to all sites. The resulting prescription at $x$ with left background $z$ has target first mismatch $s=i_z(f^{-1}x)$ and terminal site $e=s+K$. It changes the input through $e$, leaves the future untouched and keeps the vertex at $e$. Take the section with first mismatch at zero. Its roots are the pairs $(z,b)$ with $b\ne z_0$ an allowed successor of $z_{-1}$. A path reads successive vertices after $b$. If the input has first mismatch $i$, the prefix through $e$ is read on this section after translating by $i$, so the root background is $\sigma^i z$. The paired prefix is read after translating by $s$. These are finite complete prefix partitions. On the normalized source the inverse mismatch is $s-i$, determined by the prefix and the pure past. The terminal position there is $K+(s-i)$. Two comparable source prefixes would therefore have the same length, and translating back to put the inverse mismatch at zero recovers the unique original table entry. The target prefixes have constant length $K+1$ and exhaust the section.

In the ordinary step give a prefix ending at $e$ the color $(\sigma^e z,x_e)$. The child transition matrix is a permutation on phases tensored with $A$. It has no eigenvalue one by hypothesis. In the strengthened step add the terminal $B$-block, taken from the pure past when necessary, and the length of its extended terminal agreement with a point of $P$ if that length is at least $B$. More precisely, there is then a unique $w$ matching the last $B$ letters. Record the length of the entire matching suffix with $w$, which is finite. These colors determine all child colors. The terminal block determines the matching background in coordinates relative to the end, and an extended match either continues or breaks on appending a letter.

Project a finitely supported invariant vector for the strengthened child matrix onto the phase and $B$-block coordinates. Its projection vanishes, since the block graph has the same nonzero spectrum as $A$ by equality of the periodic point counts. For a state of match length strictly greater than $B$ there is exactly one possible parent color, with match length one less. Conversely each state of match length at least $B$ has a child extending its match, with this unique parent. The entries of the vector are therefore constant along each such infinite chain, hence zero. All other colors are already distinguished by the projection. This proves the required vanishing. The same reasoning works on the subset of reachable colors, by extension by zero on unreachable colors.

By Lemma~\ref{trees} both tables can be factored into swaps. A swap aligns the two terminal sites in absolute coordinates. The two phases at that site agree, so both prefixes have the same background in these coordinates. Given a path on the section and the absolute background, placement of the new first mismatch is prescribed by the difference of prefix lengths. The displacements in a product telescope upon refinement of the tables, since extending two paired prefixes by the same continuation does not affect their length difference.

\subsection{Realizing one swap}
Pad the shorter prefix on the left by its background so the two alternatives $U,V$ occupy a common window of length $d$ ending at $e$. We can always pad both further. They have the same final vertex, and begin after the same prescribed background. Each contains a mismatch with that background and the first mismatch locates its root. An occurrence with guard length $G$ means one of these words preceded by $G$ symbols of the prescribed background, whose phase is fixed relative to $e$.

For $G>10(B+d)$ distinct such ends are separated by more than $G/2$. Indeed at a smaller distance the guards agree on $B$ consecutive sites, so give the same absolute background. The first mismatch after the common part then has to be the same in the two occurrences. The prefixes would be comparable on the section, which is impossible unless they are the same prefix at the same site. This separation argument applies in every configuration.

In the strengthened case exchange all occurrences with guard $G$ simultaneously. In each affected window, for every $w\in P$, the property of agreeing with $w$ on any specified suffix is unchanged by the replacement, by the color equality. This includes suffixes shorter than $B$. Thus every old occurrence survives, since a preceding change meeting its guard can meet it only in a suffix of the changed window. A new occurrence would be separated from all surviving ones and the same argument would show that its guard was already present. The rule is an involution. It preserves all last mismatch locations $j_w$ since every edited window has the same final mismatch with $w$ in both alternatives, or agrees throughout. Legality at the joins follows from the fixed preceding background and the common last vertex.

For an ordinary swap we give a two-step implementation. Choose $G$ as above and take $D>100G$. Use the following three sets of ends.
\begin{itemize}
\item $C$ consists of occurrences with guard $G$ for which the next $G$ symbols after the window also agree with some member of $P$.
\item $I$ consists of members of $C$ with both guards of length $4G$ and with no other member of $C$ at distance at most $6G$. The right guard may be from any member of $P$.
\item $L$ consists of occurrences with left guard $D$, without a right condition.
\end{itemize}
First exchange the two alternatives at all ends in $I$. Such exchanges preserve $C$. In fact an individual exchange with both guards of length $4G$ retains its own $C$ test. The only other $C$ tests it can affect have ends within $G+d$. For distances up to $G/2$ separation excludes such tests. At greater distances through $G+d$ the other window would be inside one of the pure guards and its immediately preceding $B$ letters would also be in that guard. It could have no first mismatch. This argument works before and after the exchange. Since members of $I$ are more than $6G$ apart, their $4G$ guards survive, and every other member of $C$ within $6G$ of a change is excluded by definition. Thus $I$ survives exactly. This is the first involution.

Next exchange all occurrences in $L\setminus I$, recomputing the sets after the first step. After each such window no member of $P$ matches the entire next block of $10G$ symbols. Otherwise the two $4G$ guards would be present and the same separation and first mismatch argument, now up to distance $6G$, would exclude any other nearby member of $C$. This would put the end in $I$. These $10G$ symbols are unchanged, by separation for $L$. They shield each changed word from every later $L$ test. Indeed if a later left guard met the change, it would contain all $10G$ symbols, since the ends are separated by more than $D/2$. Thus all old $L$ tests survive, and separation from the surviving tests gives the converse for every putative new test. At each $L$ end the $I$ test is also unchanged. The external $4G$ guards are unaffected by these widely separated edits, and when both are present the preceding argument gives invariance of the nearby $C$ tests. This proves involutivity of the second step.

On a left-asymptotic point the intended occurrence at the first mismatch, when applicable, is in $L$. If it is in $I$, the first step exchanges it and the second does not. Otherwise a first-step change cannot interfere there, since there is a pure past and any later $G$-guarded occurrence is separated by more than $G/2$. The intended occurrence is exchanged by the second step. If neither prefix applies, no exchange can occur near the first mismatch. More explicitly, fix any desired depth $R$ on the section and choose $G>10(R+B+d)$. Any tested occurrence meeting or preceding the first $R$ sites from the first mismatch must follow the true background and start its prefix at that mismatch. Every other change is farther to the right. This remains true in the second step with the possibly displaced first mismatch. All maps fix the points of $P$.

Thus each swap is realized to arbitrary finite depth at the first mismatch, with its exact displacement. For a finite list of swaps, choose the depth larger than the sum of the lengths of the longest alternatives in the successive swaps plus the length of the final test. The finite list then has precisely the same effect on the first mismatch as the table. Applying this to the two tables in succession proves Proposition~\ref{adjust}. Inertness needed for the second table follows from the hypothesis on involutions.

\section{Short periodic actions in the shift forbidding a zero run}
\label{sec:periodic}
For two points $x,y$ on distinct orbits of least period $m$,
an aligned exchange interchanges $\sigma^j x$ and $\sigma^j y$
for every $j$. The choice of representatives specifies the alignment.
A primitive necklace is the rotation class of a word that is
not a proper power. Such necklaces of length $m$ in the periodic
language correspond to the orbits of least period $m$.

\begin{lemma}\label{short}
For $N\ge4$, $g\in\mathcal I(X_N)$ and $M\ge1$, a product of
involutions of $X_N$ agrees with $g$ on all points of period
at most $M$.
\end{lemma}
\begin{proof}
Work in the original symbol coordinates. At period one any
permutation of the $p-1$ nonzero fixed points is realized by
permuting the nonzero symbols, a product of involutions. This
includes the trivial case $p=2$.

For $m\ge2$ fix a point $x_a$ on each orbit of least period
$m$ and write $g x_a=\sigma^{r_a}x_{\pi(a)}$. The sum
$\mathrm{GY}_m(g)=\sum_a r_a$ in $\mathbb Z/m\mathbb Z$
does not depend on these choices. For an inert automorphism
fixing every point of smaller least period one has
\[
                         \mathrm{GY}_m(g)=0.
\]
Indeed in the sign--gyration compatibility formula
\cite[(1.1), Theorem 1.4]{KRW92} the other terms are signs on
orbits of smaller periods $m/2^j$ for $j\ge1$ with $2^j\mid m$.
They vanish in this case. See also \cite{BK87,KRW97,KRW}.
At each stage we apply this assertion to the residual inert
automorphism after correcting the smaller periods.

We adapt the frame argument of \cite[Theorem 7.2]{BLR} to
obtain explicit bounds and to treat the small periods. Take
representatives $A,B$ of distinct primitive necklaces of length
$m$, with $A^\infty,B^\infty\in X_N$. Suppose each representative
begins with a nonzero symbol and $AB$ is primitive. In every
frame of seven consecutive aligned blocks from $\{A,B\}$,
exchange the middle block. Do this simultaneously at all frames.

For the overlap check, assume two frames overlap and the overlap
meets the middle block of either. It has length at least $3m$.
Take the first three full blocks of the later frame. If alignments
differ, they contain two consecutive complete blocks of the earlier
frame. No two consecutive blocks in either of these lists can be
equal. Indeed, inside the equal pair there would be a full block
of the other tiling equal to a nontrivial rotation of the repeated
word. This contradicts primitivity and distinctness of the necklaces.
Thus the three blocks alternate, as do the two inside them.
The inner pair reads a cyclic rotation of $AB$ by a displacement
incongruent to zero modulo $m$, yet is $AB$ or $BA$. This
contradicts primitivity of $AB$.

Consequently all existing frames survive the simultaneous exchanges.
Every changed middle block belongs to a surviving frame, so the
same overlap test in the image shows that any new frame was already
present. The rule is an involution. Both alternatives and the next
aligned block start with a nonzero letter, ensuring admissibility.
On points of period at most $m$ only the two prescribed orbits are
affected, with the stated alignment. A smaller period would give
overlapping frames at distinct alignments, and period $m$ forces
all aligned blocks of a frame to agree.

We check that these exchanges realize all the required actions.
Form the graph whose vertices are the necklaces of least period
$m$ and whose edges allow at least one exchange as above.

For $m=2$ and $p=2$ there is a single necklace and the zero total
rotation forces the identity. For $m=2$ and $p>2$ the graph is
complete. Each necklace admits a representative starting at
a nonzero site. A concatenation of two distinct such necklaces
cannot have period one or two. The pairs
\[
                    (10,12),\qquad (10,21)
\]
realize two alignments differing by one. Composing the two
exchanges rotates one orbit by one and the other by minus one.

For $m\ge3$ let $C$ have a single zero and $D$ two cyclically
adjacent zeros, with other letters one. Both give points of $X_N$.
For $m\ge4$ any relative alignment leaves at least one position
occupied by $1$ in both words. Cut there. The concatenation
has three zeros, including two adjacent zeros. If it were a
proper power, the exponent would be three and the zeros would be
equally spaced, which is impossible. For $m=3$ use
$(100,101)$ and $(100,110)$. Thus we again have two exchanges
whose product gives opposite unit rotations.

Every remaining necklace has a representative $A$ starting
with a nonzero letter. At most one placement of the single zero
of $C$ away from its first position can give an imprimitive
concatenation $AC$. Indeed the repetition exponent must be odd
since the two halves differ. If it is $k\ge3$, the second half
contains at least $\lfloor k/2\rfloor$ complete periods in
length. Each such period contains a zero since the whole word
does. It follows that $k=3$, and the period $2m/3$ together with
$A$ determines $C$ completely. This also covers a word $A$
containing a symbol greater than one, in which case a whole
period in the binary half already gives a contradiction.
Since $m-1\ge2$, at least one allowed placement works.
The exception can occur. At $m=6$, the choice $A=101110$ and
$C=111011$ gives $AC=(1011)^3$.

Connectivity gives every permutation of the necklaces by
composing the edge transpositions. Each exchange contributes
opposite phases, so the lift of a required permutation has total
phase zero. The remaining correction is a vector of rotations
of sum zero. Conjugation of the opposite unit rotations by lifts
of permutations realizes each elementary difference of two
coordinates, since conjugation on the rotation subgroup just
permutes the coordinates. These differences generate the entire
kernel of summation over $\mathbb Z/m\mathbb Z$.
All factors just constructed fix each lower period pointwise,
and are inert by Section~\ref{sec:adjust}. Induct through period
$M$ to finish the proof.
\end{proof}

\section{Restriction at marked vertices}
Let $Z$ be either $X$ or $X_N$ and let $F$ be as in Proposition~\ref{adjust}. Mark at site $i$ the presence of any specified word from $P$ on $[i-l,i+l]$, for a sufficiently large integer $l$. In this paragraph and the next, $P$ is read in the vertex coordinates of $Z$. Each marked word, with its position, is preserved in both directions. To see this let $r$ be a common radius of $F^{\pm1}$, and take $l>4r+B$. On the middle of the marked word this follows by applying the rule to the background. At its left end continue the marked word with that background indefinitely to the right. The resulting point agrees with the background from the start of the word onwards, so its image does as well by preservation of $j_z$. Locality gives the claim for the left end of the original word. Use $i_z$ at the other end.

In the higher block graph with vertices these length-$(2l+1)$ words (all admissible words, with the indicated ones marked), $F$ and $F^{-1}$ act separately on either side of every visit to a marked vertex. Indeed the whole marked word is retained and all output further to the right is determined by the input from the beginning of that word onward, and likewise to the left. This includes overlapping marks. Write $Y$ for the shift avoiding the marked vertices.

\begin{lemma}\label{lift}
If an inert automorphism of an essential edge shift splits at
visits to a set of vertices, its restriction to the shift avoiding
those vertices is inert. For the edge presentation obtained by
deleting the vertices and taking the essential graph, one may
use the same radius and delay as in \eqref{inert}.
\end{lemma}
\begin{proof}
Use the adjacency matrix $A$ of the ambient graph and $C$ of the
essential graph after deletion. Let $r$ be a common edge radius.
Fix an output ray $v$ in the smaller shift from time $r$ at
vertex $w$, and a vertex $i$ of that shift at time $-D$.
In \eqref{inert} the $i$ entry on the left counts input rays
from $i$ at $-D$ producing the prescribed output from $r$ on.
The $i$ entry on the right counts the possible output rays
starting at the same vertex $i$ at $-D$ and ending in $v$.
These numbers agree for every sufficiently large $D$.

No such input or output can have a mark at or after $r$.
For every vertex $a$ in the marked set and $-D\le k<r$,
count the rays whose last mark occurs at $a$ at time $k$.
On either side the prefix has $(A^{D+k})_{ia}$ choices.
The map gives a bijection on the right rays from $a$ at time
$k$ having no further mark. Indeed, attach any infinite past
at $a$, use splitting to discard the past in the output, and
use the inverse splitting for the inverse map. Hence for the
given $v$ the two suffix counts are equal. In this comparison
the prefix is counted independently on each side. We have
not assumed that the map fixes the vertex at $-D$.

Subtract these equal contributions for every last mark.
The remaining rays avoid all marks from $-D$ onward. Since $i$
has an infinite past in the smaller shift, these rays are exactly
rays in the essential graph of that shift. The same equality
with $C$ in place of $A$ and the restricted rule in place of
the ambient rule follows. This proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]

The image of the all-zero point is constant. If needed, postcompose $f$ by the symbol transposition exchanging that constant symbol with zero. Use Proposition~\ref{adjust} for this singleton, then Lemma~\ref{lift} for the single long zero word. The exterior is $X_N$ for a fixed $N=2l+1\ge 5$. Call the restriction $u$. In $X_N$ apply Lemma~\ref{short} to the restriction and compose with the inverse of the resulting product. Now apply Proposition~\ref{adjust} for the set of all points of period at most $M$ in $X_N$. To keep the exterior nonempty, select a periodic orbit of larger period and enlarge $l$ until none of its blocks of length $2l+1$ can occur on the orbits being marked. This is possible by finiteness of the sets of phases. Lemma~\ref{lift} gives the second restriction $g_M$ with the required properties. Each of the excluded periodic points visits marks at every site. The only changes before each restriction were products of inert involutions.
\end{proof}

\section{Polynomial bounds in the endpoint construction}
In this section $N$ and the initial automorphism of $X_N$ are fixed. All polynomial bounds refer to $M$, the largest period to be removed. We record details since the number of periodic points is exponential.
\begin{proposition}\label{polynomial-surgery}
The second restriction in Theorem~\ref{main} can be made in the fixed vertex alphabet of $X_N$ with defining word lengths, forward and backward coding radii, and the delay in \eqref{inert} all bounded by a polynomial in $M$. In the delay assertion we use the higher block graph cut out in Lemma~\ref{lift}.
\end{proposition}
\begin{proof}
We first give a parallel version of Lemma~\ref{short}. Many aligned exchanges on disjoint pairs of necklaces of the same length $m$ may be performed in one frame rule provided the corresponding concatenations $AB$ have distinct rotation classes. Indeed an overlap involving a middle block with unequal alignments would force alternating blocks in both frames, hence equality of the rotation classes, by the proof of that lemma. Equal alignments between distinct pairs are impossible. There are at most $2m$ ordered cuts of any one cyclic concatenation. Thus any matching of admissible aligned pairs needs at most $2m$ layers of radius $O(m)$.

At a single period the desired action with zero total rotation is a product of a bounded number of matchings with arbitrary shifts on the exchanges. Two involutions realize every permutation of the necklaces. With fixed representatives for the necklaces take zero phase on these exchanges. A zero-sum vector of rotations is a linear combination of the adjacent differences along a path on the necklaces. Separate odd and even edges. On each of the two matchings the prescribed opposite rotations are the product of two aligned exchanges per edge, taken in parallel.

Any matching of prescribed aligned exchanges is a product of a bounded number of matchings to which the frame construction applies. For each desired pair of representatives $A,B$ choose one nonzero position in each, possibly different. Choose an intermediate word $C$ having a $1$ at both positions. Cutting the two representatives in each exchange at the respective common nonzero position gives concatenations of $A,C$ and $B,C$ which we require to be primitive. There are at least $c\lambda^m$ candidate words for large $m$, with $\lambda$ the Perron root of $X_N$ and $c>0$ independent of the pair. Indeed forcing the two symbols to $1$ in an arbitrary period-$m$ point costs at most a factor $p^2$, because changing letters to $1$ creates no new zero run and each resulting word has at most $p^2$ preimages. Imprimitive words number $O(m\lambda^{m/2})$. Exclude the original two orbits. For an imprimitive concatenation the repetition exponent is odd and at least three. The first half determines the second for each such exponent, excluding at most $2m$ further words in total since each exponent is an odd divisor of $m$, for each of the two halves specified by $A$ or $B$. This proves the bound after reducing $c$ by a fixed factor. Thus there are at least $c\lambda^m/m$ intermediate necklaces per pair, while the total number of necklaces is at most $C_0\lambda^m/m$. Split the matching into a bounded number of batches with fewer than $c\lambda^m/(4m)$ pairs. Within each batch choose the intermediates greedily, distinct from one another and from all participating necklaces. The three exchanges $AC,BC,AC$ with the indicated alignments realize the prescribed exchange. Other pairs in the same period are unaffected by the completed three exchanges even if they supply intermediates for a different batch. For the finitely many small $m$ use Lemma~\ref{short} and take a maximum over their finitely many compatible actions. This proves the claimed polynomial radius bound on the periodic correction and its inverse, by summing the radii over all layers and all periods. More explicitly, at most six matchings suffice for the permutation and rotations together. There are boundedly many batches and at most $2m$ layers of radius $O(m)$ per exchange matching, giving $O(M^3)$ before endpoint adjustment.

We can use $B=2M^2+2$ in the endpoint construction by comparing two periodic points over a common period. For a common radius $r$, the initial left rays for $E_z$ are determined through time $r$ by the inverse rule for $f$ and locality of the forward rule on the fixed background. More explicitly the image of a specified left ray through zero is a union of rays through $r$, since membership is tested by $f^{-1}$ through zero. Equality of their counting rows with the target counts after common refinement takes at most the number of vertices of $X_N$ extra steps. For a fixed matrix, any vector eventually mapped to zero is killed within that bound. Thus one can take $K=O(r+B+N+p)$.

The target forest has constant terminal depth $K$ with the mismatch counted as depth zero. In Lemma~\ref{trees} the internal nodes outside the target therefore have depth at least $K$. Moving any such subtree to a missing internal position reduces its depth, so the height never exceeds $K+r$. At the smallest missing depth, assign to each missing node a distinct surplus node of its color. At least a fraction $1/(K+r+1)$ of these assignments use the same surplus depth. Perform this subfamily simultaneously, since all its prefixes are pairwise incomparable. Repeating fills the depth in polynomially many rounds. Indeed at the beginning of that depth the logarithm of the number of nodes is $O(K+r+\log |P|+\log(N+p))$ and each round removes the stated fraction. The final permutation is a product of two involutions within colors. In more detail, if $b$ nodes are missing at a depth, after $j$ rounds at most $b(1-1/(K+r+1))^j$ of them remain.\par

The proof of realization works for a family of disjoint prefix exchanges on a common antichain. Use one common choice of guard lengths for the whole family. The bound on displacement in one such round is the maximum length of an alternative in that round because the first mismatch selects at most one prefix. Pad all prefixes to the common maximum length, using their respective phases, and take the unions for $C,I,L$. The separation argument uses precisely incomparability and the uniqueness of the background on $B$ sites. The two alternatives at one occurrence retain its own preceding background. Take $R$ to be twice the sum of the maximum alternative lengths over the rounds, plus $2(B+K+r+1)$. With $d$ the largest padded length needed, take $G=20(1+R+B+d)$ and $D=101G$. Thus the resulting radii are polynomial, first in the ordinary step and then again in the strengthened step with the new radius. In choosing the final mark length, an additional orbit of period $M+1$ can be retained, by increasing the length to exceed $(M+1)^2$. For example, put $T=1+r+B+M$ at the start of a pass.
The height and the logarithm of the number of nodes at a level
are $O(T)$. Thus $O(T^2)$ rounds per level, or $O(T^3)$ rounds
in all, suffice. The common guard lengths and the radius per
round are $O(T^4)$. One pass therefore gives radius $O(T^7)$.
Two passes starting with $O(M^3)$ still give polynomial radii,
which is all that we need.

For the delay apply Lemma~\ref{lift}. In the ambient higher block
graph the image of the power $2l$ of the adjacency matrix lies
in the subspace of functions of the final symbol, since after $2l$
shifts only the last symbol of the original vertex word is retained.
The action there is given by the original matrix on $N+p-2$
states. Every vector eventually killed by a power is therefore
killed in at most $2l+N+p-2$ steps. The two sides of
\eqref{inert} agree within that delay. The mark length, the two
local radii and the delay are all polynomially bounded.
\end{proof}

\section{Compatible maps on embedded shifts}
\label{sec:compatible}

Write $\mathcal I(Z)$ for the inert group of a shift of finite type
$Z$, and $\mathcal J(Z)$ for the subgroup generated by its inert
involutions. This subgroup is normal. We use the right-ray dimension
representation. All graphs in this section have unit edges after
subdivision and we discard edges on no bi-infinite path when
presenting a shift. An essential graph may have transient edges
between recurrent components.

\subsection{Edits on bounded intervals}

A useful elementary observation is that an invertible local rule
on a shift of finite type is inert if it admits the following
right-ray truncation. At every vertex $i$ there is a bijection on
the right-infinite paths starting there at time zero which agrees
with the rule from some fixed time $D$ onwards. Indeed for any
output ray from time $D$ beginning at $w$, the number of its
preimage rays from $i$ at zero is then $(A^D)_{iw}$, where $A$
is the adjacency matrix. We take $D$ at least the coding radius
so that the specified output uses only the right ray. This gives
the identity on all ray classes.

We will use edits on disjoint intervals of uniformly bounded length.
The intervals, including their ends, are selected by a local rule,
and we require that they remain the same after making any subset
of the prescribed edits. Each edit is a permutation of the
admissible fillings given the unchanged data, preserving the two
endpoint vertices. Its choice and the choice of the inverse are
local and independent of edits on the other intervals. The resulting
map belongs to $\mathcal J(Z)$. In fact, on each finite set of
fillings a permutation is a product of two involutions. One may
reverse every cycle by numbering it from its lexicographically least
word and sending index $j$ to $-j$ modulo its size. This reverser
and its product with the permutation give the two factors.
Locality follows because the intervals have bounded length, and one may
follow each cycle for a uniformly bounded number of steps. Each
factor is inert by the right-ray observation, keeping just edits
whose left endpoints lie far enough to the right of time zero that
their tests are fully inside the ray.

Here is a precise version of the application to cuts. Put a cut
immediately after each of a designated set of unit edges. Its label
is the terminal vertex, or a refinement of that vertex determined
by the designated edge. Marked vertices are included by designating
all edges entering them. We require that the cut positions and
labels be preserved. Splitting means that on each side of a cut
the output on that side is determined by the input on that side
and the cut label. We require this for the map and its inverse,
including on points having just one cut. The edge ending at the
cut belongs to the left side.

\begin{lemma}\label{lem:compatible-bounded}
If an automorphism splits at these labeled cuts and fixes pointwise
the subsystem with no cuts, it belongs to $\mathcal J(Z)$.
\end{lemma}
\begin{proof}
By compactness every change takes place within a bounded distance
of some cut. Otherwise a limit of configurations centered at changes
would contradict the hypothesis on the subsystem. With the labels
fixed, each finite gap carries a permutation of its possible words because
gluing at the specified vertices is independent, the final edge
supplies the required label, and splitting in both directions gives
the inverse permutation. The admissible fillings have no
designated edge before their final edge, and that edge realizes
the prescribed cut label. In particular combining any admissible
filling with the outside of the gap preserves all the cuts and
labels. The same independence holds on the unbounded end intervals.

For short gaps take the whole gap as one interval. For sufficiently
long gaps only two bounded end strips may change. Take them with
a fixed middle longer than twice the coding radius between them.
The rules on the two strips depend only on the respective ends,
the adjacent unchanged data and the cut labels. In particular
each strip is permuted independently with its endpoints fixed.
For an unbounded end interval use the same argument on its single
end strip. All choices of intervals can be made by bounded tests.
This gives exactly the bounded edits above. No density assertion
about points with two cuts is needed.
\end{proof}

The argument also applies when an exterior set of edges and fixed
collars of a specified width around them are unchanged, and the
remaining gap interiors are acted on independently for each fixed
choice of these data. In this case take the variable parts of
short gaps, or the two variable end strips of a long gap, as the
intervals. The exterior positions, collars and the fixed middle
are the unchanged data. This version will be used to compare
different graph presentations.

\subsection{Cutting off an inert action}

Let $Y\subset Z$ be shifts of finite type, at first presented as
an essential edge subgraph of the ambient graph. Call an edge
outside that subgraph exterior. We claim there is a homomorphism
\[
 e_{Z,Y}\colon\mathcal I(Y)/\mathcal J(Y)
                 \longrightarrow \mathcal I(Z)/\mathcal J(Z).
\]
For an empty subshift the group is trivial and we take the
identity as extension. This construction uses the inert extension
method of Kim and Roush \cite{KRstruct}. For finite-order extensions
and the rank matching at the boundaries compare \cite[Lemma 2.3]{BF},
\cite[Theorem 2.4.8]{Long} and the proof of \cite[Lemma 3.8]{BB}.
Our additional requirements are multiplicativity modulo inert
involutions, invariance under changes of presentation and
compatibility for a chain of inclusions. For the presentation
question compare also the masking lemma
\cite[Lemma 3.18]{Nasu}, \cite[Proposition 2.5]{BB}.

Write $C$ for the essential adjacency matrix of $Y$ and fix
$u\in\mathcal I(Y)$. Take a common radius $r\ge1$ of $u,u^{-1}$. Apply
\eqref{inert} with $C$ in place of $A$ and choose a common
delay $D$ for it and its reflection, also for $u^{-1}$.
This works for essential graphs, including those with
transient edges.

On a long central interval $[0,s)$ record the pair
\[
              W=(x[0,s), (ux)[0,s))
\]
for a realization in $Y$. With outer vertices fixed, consider all
possible input strips of length $D+r$ on either side that give
this pair. Use $s>10r$. The two lists are independent since only
the first and last $r$ output tests can see those strips. They
depend only on the outer vertices and bounded portions of the
pair at the corresponding ends. Every path so obtained is legal
because the outer vertices have infinite past and future.

The lists have the same sizes as the corresponding output-strip
lists for the reversed pair and the rule $u^{-1}$. For the left
list prescribe both right rays $x[0,\infty),(ux)[0,\infty)$.
Inputs realizing them form a disjoint union of rays from $-r$,
obtained by adjoining all allowed $r$-edge strips to the first
ray. Their images under $u$ are exactly the analogous union
obtained by adjoining strips to the second ray for $u^{-1}$.
Their counting columns have equal dimension classes, so after increasing
$D$ they are equal at that delay. The increase can be uniform
because only finitely many counting columns occur. Make this
choice for both ends before using the strips. Multiplying
by $C^D$ counts exactly the longer left strips with specified
initial vertex. The finite pair gives the same tests. The right
list uses the reflected equality.

Each path with the given endpoints determines a unique pair $W$,
since the input includes both strips and can be extended in $Y$.
The fiber over $W$ is the Cartesian product of its two strip
lists. Replace the first central word by the second, retaining
the lexicographic ranks in the two lists for the reversed pair.
The same construction for $u^{-1}$ gives the inverse on these
fibers and hence on all paths. The local radii in the two directions
are uniform in $s$. In particular if $u$ is an involution then
so is this path operation. On a one-ended interval use the single
available strip and on a two-sided infinite interval use $u$.
The ray counts just proved give the one-ended bijections directly.

Keep all exterior edges and arbitrarily wide fixed collars of
$Y$ edges beside them. Apply the path operation to the remaining
portion of each run of $Y$ edges, using the identity when too
short. The resulting map $K$ is an automorphism of $Z$. It
preserves exterior edges with their positions, splits at their
ends, and restricts to $u$ on $Y$. To see inertness, on a right ray
put a further artificial boundary at its beginning, treating
the initial run the same way with a fixed left collar. This
gives a bijection on rays from each vertex and changes the rule
only within a bounded initial distance. If $Y=Z$ take $K=u$.

Any two splitting extensions of $u$ preserving the exterior edges
and their positions differ by an element of $\mathcal J(Z)$,
by Lemma~\ref{lem:compatible-bounded}, with the entire exterior
edge as label. Thus we may use $[K]$ to define the image of $u$.
Composition gives a splitting extension of the composition, so
this is a homomorphism. The involution case above proves that it
kills $\mathcal J(Y)$ and gives the asserted $e_{Z,Y}$.

\subsection{Naturality and nested restrictions}

Any inclusion of shifts of finite type has an edge presentation
of the specified kind. One can use sufficiently long overlapping blocks
in the ambient system to check membership in the smaller one,
and retain only edges occurring there. The same construction
works for a finite chain of inclusions.

We verify independence of the presentation, including transport
by a conjugacy of pairs $\phi:(Z,Y)\to (Z',Y')$. In two chosen
presentations let $P(x)$ denote the exterior positions in $x$,
and $P'(\phi x)$ those in $\phi x$. There is a common integer
$d\ge2$ bounding the coding radii of $\phi^{\pm1}$ such that
these sets lie in one another's $d$-neighborhoods. Indeed, if
an exterior position in one system could occur with arbitrarily
large intervals of nonexterior edges about it in the other, a
centered limit would contradict the identification of the two
subsystems.

Choose cutoffs $K$ for $u$ and $K'$ for $\phi u\phi^{-1}$ with
collar widths greater than $30d$. Both $K$ and $J=\phi^{-1}K'\phi$
preserve $P(x)$ and the $10d$ collars around $P(x)$, in both
directions. For $J$, the entire inverse coding window at these
positions sees unchanged data. Elsewhere a new exterior edge is
impossible by the neighborhood bound, since $K'$ preserves $P'$.
Fix the exterior positions and the $10d$ collar data in the first
system. They determine the second exterior positions. Each
remaining variable interior acts independently under $J$ in
the following precise sense. For an output site in that interior,
the inverse coding window before $\phi^{-1}$ and the gap of $P'$
containing it involve no other variable interior, even after
enlargement by the coding radius of $\phi$. In fact each first
exterior edge has a second exterior edge within $d$ of it,
separating the two neighboring variable interiors with room to
spare. The forward and inverse rules for $K'$ act separately
between those separating edges. The same reasoning works if
there are exterior edges on just one side. This proves the
claimed independence for $J^{\pm1}$, and for $K^{\pm1}$ it is
part of the construction.

Now $JK^{-1}$ is the identity on $Y$. Its changes are confined
by compactness to a bounded neighborhood of $P(x)$. The fixed
collar version of Lemma~\ref{lem:compatible-bounded} applies.
Thus $e_{Z,Y}$ is independent of the edge presentation and is
natural under conjugacy of pairs.

For $Y\subset Z\subset W$ use simultaneous edge presentations.
The direct cutoff from $Y$ to $W$ preserves $Z$ and restricts
there to a cutoff from $Y$ to $Z$, since all the same $Y$-run
tables may be used. It splits also at the edges outside $Z$ and
keeps them fixed. Uniqueness modulo $\mathcal J(W)$ proves
\[
                    e_{W,Y}=e_{W,Z}\,e_{Z,Y}.
\]

Finally, if $g\in\mathcal I(Z)$ splits at labeled cuts as above,
let $Y$ be the shift with no cuts and suppose $u=g|_Y$ is inert.
After discarding edges in the cut-free graph which occur on no
bi-infinite path there, every designated edge is still exterior.
A cutoff from this essential $Y$ therefore fixes all designated
edges and splits at the stated cuts. For a label which specifies
only the terminal vertex this still holds because the rule on the
right of a fixed exterior edge uses only the following run and
its initial vertex, regardless of the name of that edge.
The residual of $g$ by the cutoff splits at the same labeled
cuts and fixes $Y$ pointwise. Lemma~\ref{lem:compatible-bounded}
gives
\begin{equation}\label{eq:compatible-restrict}
                       [g]=e_{Z,Y}([u]).
\end{equation}
For cuts before edges one uses the reflected construction,
which gives the same class by uniqueness since one can take the
same path permutations with the same collars on all the runs.

\subsection{The common target}

For the fixed $p$-shift $X$ put $Q=\mathcal I(X)/\mathcal J(X)$.
Let $Z$ be a shift of finite type with entropy below $\log p$ and
at most as many orbits of each least period as $X$. We use the
relative form of Krieger's embedding theorem
\cite{KriEmb}, \cite[p.~14]{BK93}, \cite[Theorem 2.4]{BB}.
Every prescribed embedding into $X$ of a subsystem of $Z$
extends to an embedding of $Z$. Taking the empty subsystem
gives existence. These hypotheses pass to subsystems.

For each embedding $\iota:Z\to X$ define the homomorphism
\[
 c_{Z,\iota}(g)= e_{X,\iota Z}\bigl([\iota g\iota^{-1}]\bigr)
       \quad\text{in } Q.
\]
Write $c_Z(g)=1$ to mean that $c_{Z,\iota}(g)=1$ for
\emph{every} embedding $\iota$. This condition is invariant under
conjugacy, by composing embeddings. All products of values are
taken at a fixed embedding. Each homomorphism kills $\mathcal J(Z)$.

For $Y\subset Z$ and $u\in\mathcal I(Y)$, naturality and the
nested identity give, whenever $[g]=e_{Z,Y}([u])$,
\[
         c_{Z,\iota}(g)=c_{Y,\iota|_Y}(u).
\]
As $\iota$ varies, its restrictions exhaust the embeddings of $Y$
by the relative theorem. In particular, for a splitting at
labeled cuts with inert restriction to the cut-free shift $Y$,
\eqref{eq:compatible-restrict} gives
\begin{equation}\label{eq:bal-cut}
 c_Z(g)=1\quad\Longleftrightarrow\quad c_Y(g|_Y)=1 .
\end{equation}
This uses no assertion about injectivity of a cutoff homomorphism.
The argument applies to timed graphs by reading them in unit time.
The last unit edge remembers its timed edge, so cuts at terminal
ends of specified timed edges are allowed. The empty shift has
only the identity class.
\section{Normalizing a positive loop without changing the automorphism}
\label{sec:stabilizer}

For timed graphs, the conjugacies from positive shears and
their ambiguity up to simple automorphisms, see
\cite[Sections 2--3]{BW} and \cite[Section 5]{BBBD}.
We specify conventions since the dimension calculation below
uses columns. See also \cite{Boyle02,BSK} for the distinction
between a positive path and its algebraic multipliers.

Let $R=\mathbb Z[t]$. A timed graph has counting matrix $A$ over
$t\mathbb Z_+[t]$, each edge contributing a monomial of degree
equal to its positive integer length. Write $D=I-A$. A positive row
move with multiplier $I+t^a e_{ij}$, $i\ne j$, groups one edge
$i\to j$ of length $a$ with each possible following edge. A positive
column move with the same multiplier groups it with each possible
preceding edge. We include inverse moves, with negative signs in the
multipliers. An inverse move includes the choice of the
full list of grouped edges to be opened. In particular we require
the forward grouping from its proposed endpoint. We read paths in unit time and retain the time of each
edge boundary except those removed or inserted. We allow isolated
vertices, called blank coordinates. A positive loop starts and ends
at the same presentation, and has level at least $m$ if every move
uses $a\ge m$. Relabelings of parallel edges of equal lengths may
also occur, without affecting the level.

\begin{lemma}\label{lem:stabilizer-action}
If the total left and right multipliers of a positive loop are $U,V$,
respectively, the induced forward map on the right-ray dimension
group is $[x]\mapsto[Ux]$ on $R^d/DR^d$, where $d$ is the matrix
size. In particular an inert loop has $U=I+DH$ for a polynomial
matrix $H$.
\end{lemma}
\begin{proof}
A ray specified from an old vertex $i$ at time zero is represented
by $e_i$, the $i$th coordinate column. Multiplication by $t$ decreases
the time by one. Refinement over incoming edges gives exactly the
column relations of $D$. Equivalently one first uses unit edges and
eliminates the private subdivision vertices by their relations.
Time translation is invertible since $A=tA_1$ and $A$ acts as the
identity on the module. Indeed $A_1$ commutes with $D$, so it
induces an inverse to $t$. Vertices without infinite pasts have zero
class by repeated refinement. Remaining vertices without infinite
futures form an acyclic part and their classes can be eliminated
successively using incoming edges. No such vertex occurs as a
predecessor of a vertex with infinite future, so this imposes no
new relation there. We need only compute on vertices supporting
actual rays.

Under a row move the only old starting vertex that can disappear
at time zero is $j$. For a specified ray there, the images with
the visit retained give the corresponding new ray at $j$. The
other images begin at $i$ at time $-a$ with the prescribed grouped
edge. Their contribution is $t^a e_i$. This gives the stated left
multiplier. Under a column move only a ray beginning with the
selected edge needs consideration. Its images begin with one of
the grouped edges, with classes adding to $e_i$ by refinement over
the original incoming edges at $i$. That column of the presentation
has not changed. Thus the column move gives the identity on
representative columns. Parallel-edge relabelings do also. Inverse
moves give the inverse module maps. The final assertion follows
column by column.
\end{proof}

\begin{proposition}\label{prop:stabilizer-normalize}
Every positive loop of level at least $2b$, $b\ge1$, inducing an
inert automorphism can be followed by a positive loop of level at
least $b$ inducing the identity so that both total multipliers
of the concatenation are identity matrices. It suffices to adjoin
$d$ blank coordinates. No additional bi-infinite paths are needed
in the appended loop.
\end{proposition}
\begin{proof}
We have $UDV=D$. Write $U=I+DH$ by
Lemma~\ref{lem:stabilizer-action}. Since $\det D$ has constant term
one, cancellation gives $V^{-1}=I+HD$. Put $G=I+HD$. The matrix
$H$ is divisible by $t^{2b}$ because $D$ is invertible as a formal
power series and $U-I$ is divisible by $t^{2b}$.

At the presentation $P=D\oplus I_d$ consider pairs of multipliers
\[
  (I+PK,\ (I+KP)^{-1})
\]
when the indicated matrices are invertible. They preserve $P$.
Such pairs are determined by the inverse right multiplier, by
cancellation of $P$. For products of pairs in which later left
multipliers multiply on the left, the inverse right multipliers
also multiply on the left.

First take $K=t^a e_{ij}$, $a\ge b$, with $j$ blank and $i\ne j$.
Write $P=I-\widehat A$. Left multiply by $I-\widehat A K$.
This adds edges to the blank sink $j$, one for each edge
ending at $i$, with duration increased by $a$. These are inverse
row moves, since $j$ has no outgoing edges. Right multiply by
$I-K$, ungrouping this family to put in the edge $i\to j$ of
length $a$. Left multiply by $I+K$ to delete this edge, using the
empty outgoing list at $j$. The successive presentations are
\[
  P-\widehat A K,\qquad P-K,\qquad P,
\]
and the multipliers are the required pair. No bi-infinite path
uses any of the new edges. The case of blank $i$ follows by
transposing and inverting the analogous loop for $K^{\mathsf T}$ on
the transposed presentation, since $KPK=0$. Negative coefficients
follow by inverting loops as well. In particular an arbitrary
off-diagonal rectangular block in $K$ between the original and
blank coordinates, divisible by $t^b$, can be realized by
multiplying these pairs, since the cross products $K_1 P K_2$
within such a block vanish.

It remains to obtain inverse right multiplier $G\oplus I_d$.
The matrix identity
\[
 \begin{pmatrix}I&0\\-t^b U^{-1}D&I\end{pmatrix}
 \begin{pmatrix}I&t^{-b}H\\0&I\end{pmatrix}
 \begin{pmatrix}I&0\\t^b D&I\end{pmatrix}
 \begin{pmatrix}I&-t^{-b}G^{-1}H\\0&I\end{pmatrix}
 =
 \begin{pmatrix}G&0\\0&U^{-1}\end{pmatrix}
\]
follows by multiplication, using $DG^{-1}=U^{-1}D$ and
$I-DG^{-1}H=U^{-1}$. Each factor on the left has the form
$I+KP$ just realized. In particular the apparent negative powers
of $t$ leave entries divisible by $t^b$. Multiply by $I_d\oplus U$
using the given elementary factorization of $U$ on the blank
coordinates. This gives $G\oplus I_d$ as claimed, hence the
original pair of multipliers after stabilization. Append the
inverse of the constructed loop to cancel that pair.
\end{proof}

This normalization controls the degrees of individual moves. It
gives no bound on the sizes of intermediate polynomial matrices.
\section{A sparse positive path for a large minimum period}
\label{sec:sparse-path}

We need a version of the path decomposition of a conjugacy
with large minimum edge length and control on the union of its
graphs. For the qualitative theory see \cite[Theorem 4.1 and
Remark 6.4]{BW}, and for cut displacements and splittings see
\cite[Section 5]{BBBD}. Here we give the construction for a family of shifts of finite type $Y$
over a fixed alphabet, indexed by an integer $M$ tending to infinity.
Suppose the following bounds hold.
\begin{enumerate}
\item There are constants $C\ge1$ and $1<\lambda<p$ such that
the number of words of length $n$ in $Y$ is at most $C\lambda^n$
for all $M,n$.
\item $Y$ has no points of least period below $M$, and membership in
$Y$ is determined by allowed windows of length $w$, polynomially
bounded in $M$.
\item An automorphism $g$ of $Y$ and its inverse have common coding
radius $r\ge1$ polynomially bounded in $M$.
\end{enumerate}
Fix $\frac1p<\alpha<1/\lambda$. For matrices of polynomials,
absolute value means coefficientwise absolute value, and maxima
are also coefficientwise. A timed graph has edges of positive
integer lengths and its matrix records an edge $i\to j$ of length
$a$ as $t^a e_{ij}$. Our moves on $I-A$ are row or column
multiplications by $I\pm t^a e_{ij}$, $i\ne j$, implemented by
grouping an edge with its successors or predecessors, or undoing
such a grouping. We allow unused vertices.

\begin{proposition}\label{prop:path-sparse}
There is a timed presentation of $Y$ and a positive loop in that
presentation inducing $g$, with both row and column moves allowed,
having the following properties. Let $A_s$ range over all its graph
matrices and let $E_s$ range over its individual multipliers on both
sides. Put
\[
 \Delta=\max_s A_s+\sum_s |E_s-I|.
\]
For some absolute $c>0$ every entry is divisible by $t^{\lfloor cM\rfloor}$.
For some $\eta>0$ and all sufficiently large $M$,
\[
 \operatorname{tr}\bigl(\Delta(\alpha)^k\bigr)
       \le e^{-\eta Mk}\quad(k\ge1),
 \qquad \rho\bigl(\Delta(\alpha)\bigr)\le e^{-\eta M}.
\]
In particular the trace sum over all positive $k$ tends to zero.
There is no assertion that the number of vertices is polynomial.
\end{proposition}

\subsection{Cuts of controlled radius}

Put $m=\lfloor M/100\rfloor$ and $l=50m$, taking $M$ large
enough that $m\ge1$. There is an equivariant local choice $S(x)$
of cuts with gaps in $[l,2l)$, using polynomial radius. To see this,
first give each site its word of length $w+l$ starting there as a
color. Equal colors at sites of distance $d$ with $0<d<l$ would
produce a point of period $d$ by repeating the intervening word.
Indeed the matching forces every length-$w$ test of this periodic
point to occur in the displayed interval.

Here are details to keep the second coloring small. Write the
initial colors as distinct binary strings of length $a=O(w+l)$,
and view these strings as coefficient lists of polynomials of
degree below $a$ over a prime field of size $q_0$ with
$2la<q_0<4la$, using Bertrand's postulate. At each site take the
least field element, in the usual ordering of representatives,
where its polynomial differs from the polynomials of every
neighbor at positive distance below $l$. Such an element exists
by the root bound. The argument and value together form a proper
coloring with at most $q_0^2$ colors. Take the colors in order and
insert a cut at every site of the current color with no earlier
cut at distance below $l$. This maximal separated set has the
required gaps, and the extra radius is at most $(q_0^2+1)l$.

We use cut sets on pairs $(x,y)$ with $x\in Y$ and $y=gx$.
One can pass from $S(x)$ to $T=S(y)$ by a bounded number of
equivariant local steps as follows. Each step or its reverse
inserts at most one cut in each current gap. All gaps throughout
are between $10m$ and $3l$, and the tests have polynomial radius.
First insert the members of $T$ at distance at least $10m$ from
$S(x)$, in order of their ranks within each old gap, in at most
two rounds. Every remaining member of $T$ has a unique mate in
$S(x)$ at distance below $10m$, and these mates are distinct.
Leave coincident pairs alone. For each mate $s$ which must move,
insert a helper at $s+20m$, then delete $s$, insert its partner,
and delete the helper, using four simultaneous steps. Other
members of $T$ are at distance greater than $40m$ from $s$.
Thus the helpers separate simultaneous deletions and insertions
and give the claimed gap bounds. Finally remove old cuts outside
$T$ by reversing the rank procedure within the gaps of $T$.

\subsection{Presentations and elementary changes}

At each cut $u$ store the pair of windows
\[
 x[u-a_-,u+a_+),\qquad y[u-b_-,u+b_+).
\]
Each of the four extents is between $H$ and $H+r$, where $H$
is polynomially bounded and chosen larger than
$100(l+r+w+1)$ plus twice the largest radius of the cut tests
on pairs. There is a vertex for every occurring label. Draw an
edge of length $v-u$ for each possible pair of specified labels
at consecutive cuts $u,v$, counting the same possibility only
once. These are presentations of the original pair shift. In
fact consecutive windows match on their overlaps, and a path in
the presentation therefore gives well-defined words in both
tracks. The unit change in time in the subdivided graph records
the position relative to the cuts. Every local test for $Y$,
$g$, and the cut rule is read in the stored windows. Conversely
the given pair determines all labels, edges and cuts uniquely.
These assertions hold as well when one extent is changed by one
between two successive labels, provided one uses edges actually
arising from pairs. Along the time axis the left and right ends
of each window move forward, and adjacent windows overlap.

Start with cut set $S(x)$, $a_-=a_+=H+r$, $b_-=b_+=H$.
Here the $y$ window is determined by the $x$ window. Perform the
cut changes above with these extents. Then change the extents one
at a time by one unit to end at
$a_-=a_+=H$, $b_-=b_+=H+r$, with cuts $S(y)$. Now it is the $x$
window that is determined by the $y$ window. Identifying the last
presentation with the first by the primary window, namely the
$y$ window at the end and the $x$ window at the start, gives the
desired map $g$.

For a cut insertion use old vertices $i,j$ and new vertices $z$.
The new labels distinguish old from inserted positions by the local
tests. Each old edge $i\to j$ that must be split has a uniquely
determined intermediate vertex $z$ and split lengths. The two
outer windows cover the intervening one. Conversely, given $z$,
any incoming $i\to z$ can be combined with any outgoing $z\to j$.
Indeed these are consecutive edges of the new presentation and
their paths extend on both sides. First create all the outgoing
edges at $z$ by inverse column moves, using the empty incoming
list at $z$. Now use inverse row moves to ungroup the requisite
collections of $i\to j$ edges, creating the $i\to z$ edges.
There are no adjacent inserted vertices. Thus no new outgoing
list being used here changes during the ungroupings. The reverse
path handles deletions. Retain an unchanged vertex between these
stages, and take fresh coordinates for the inserted vertices.

For changes in the extents use a subdivided version of the
presentations. Every edge of length $d$ is split at distance
$\lfloor d/2\rfloor$ from its start through a private midpoint
vertex, whose label includes the ordered pair of endpoint labels
and the duration. This subdivision uses the insertion procedure
just given. Call the two sets of vertices $A$ and $B$ in this
paragraph, where $A$ is the set of cuts and $B$ the set of
midpoints. To increase a past extent by one, use a fresh copy
$A'$ of the enlarged labels. This is an incoming split of $A$ since
the preceding midpoint label determines the extra letter and
every outgoing choice remains possible, by the gluing property
of the windows. Create the copied outgoing list of each $A'$
vertex by inverse column moves. For each edge from a midpoint
to an old cut, expand it by a row move and regroup by an inverse
row move through the determined new cut. Delete the outgoing
lists of the now unused old cuts by column moves. Next split
each midpoint according to its incoming new cut, again using
fresh coordinates $B'$ and the same procedure. Its outgoing
new cut has already been determined. The new midpoint label
is precisely the pair of new endpoint labels together with the
duration. Reversing the construction decreases the extent.
The reflected procedure, using outgoing splits and exchanging
rows and columns, treats the future extents. The bipartition
ensures the pivots always have distinct endpoints, including
on a subdivided loop. Temporary grouped edges can be loops.

Use the same two successive incoming splits, with no change in
the windows, to move to a fresh identical presentation. Include
$q$ such transfers, where $q\ge H+r+10$ is polynomially bounded,
between the final and the initial charts. In the first of these
transfers the final labels may be identified with initial labels
as described above. Equivalently we can place this identification
at any one of the identical transfers, as the rest are just
copies. When using the midpoint version, the identification
acts on both endpoint labels of every midpoint. To arrange a
single loop, start at the initial subdivided presentation,
undo the subdivisions before the cut changes, and restore them
afterwards. Use fresh sets of indices at every change of extent
and every identical transfer, except for returning to the initial
ones in the last transfer. In particular the identical transfers
form a string of distinct layers. None of their interior indices
is used elsewhere. One can insert two additional
fresh identical transfers before this string, so that its ends
are distinct. All these are recodings of the pair, until the
specified identification. This proves the assertion about the
induced map.

\subsection{Counting paths through the union of the layers}

We prove the estimates in Proposition~\ref{prop:path-sparse}.
Every monomial occurring in a move is an actual edge at one
of its two endpoints. Every duration appearing in $\Delta$ is
between $m$ and $6l$. Include the intermediate grouped edges
in this assertion. There are polynomially many types of vertices. A stage here is a whole change of cuts, extents or subdivision,
possibly implemented by many elementary moves. Each type records the stage and whether the vertex is a cut or a
midpoint, and for a midpoint its duration. A retained cut may
be assigned its creation stage. All its windows are unchanged
while it is retained. For given vertices and duration the
multiplicity in $\Delta$ is polynomially bounded. Here and below
a polynomial bound is uniform in the choice of the vertices.
In each half of an extent change, perform every expansion
immediately followed by its regrouping. For a direct cut edge
or subdivision edge there is at most one
possibility per stage. A temporarily grouped edge between two
midpoints has its intervening cut specified by the midpoint
labels. Between two enlarged cuts the old intervening midpoint
is specified by truncating the two cut labels, with the duration
specified as well. Even if the same edge occurs at several
intermediate times its multiplicity in the maximum is counted
only once per parallel copy. In every split or merge each
incidence between specified labels is created, transferred or
deleted only a bounded number of times. A copied list is created
separately for each fresh vertex, whose index is part of the
incidence. Thus the sum over the individual moves also has only
polynomial multiplicity per pair and duration.

Consider first a path in the union for which all labels can be
read using a common pair of coordinates $(x,y)$ without crossing
the identification. A midpoint at time $u$ represents the union
of the two endpoint windows, placed at their specified offsets
from $u$. In either track the label at time $u$ contains $[u-H,u+H)$.
Adjacent labels thus overlap for at least $2H-6l>w+2r$ positions.
Along every edge of the path the left endpoints and
the right endpoints of the stored intervals in each track are
nondecreasing, and the intervals overlap. To verify this for an
intermediate split, the old midpoint can be adjacent to an
enlarged cut, in which case its label at that cut is a truncation
of the enlarged label. A new midpoint is adjacent only to enlarged
cuts. For an edge from a cut to the old midpoint the left
endpoint is therefore unchanged or moves forward. For an edge
from the old midpoint to a cut the right endpoint is unchanged
or moves forward. All other comparisons follow from the gap
bound and the change of at most one in an extent. Grouped edges
have the same property by passing through the intermediate
vertex. Adjacent labels agree on the entire overlap by their
construction from actual pairs. This argument uses the
orientation in physical time, also for a move traversed in reverse.

Consequently a closed path of duration $n$ using a common chart
is specified, once the types and edge durations are given, by a
word of length $n$ in the first track, up to the parallel edge
choices. Indeed, repeat the path periodically. All tests for
$Y$ and $y=gx$ hold locally, and the first track determines the
second. We only need the label consistency for this count. The
path need not satisfy any one stage's cut rule throughout.
An open path of duration $n$, including a single vertex with
$n=0$, requires at most
\[
           C\lambda^{n+2(H+2r+6l)}
\]
choices of label sequences. To justify the estimate at the two
ends, extend the first track on the left using an actual pair
realizing its first label, and on the right using one realizing
its last label. All first-track windows overlap in sequence
and the local tests for $Y$ have size less than $H$. These two
extensions therefore form a legal point of $Y$. The second track between the first and last vertex times is determined by the first. At each such site some label is centered within $6l$, so it contains the entire radius-$r$ input there. At the left
edge where its required input may precede the first-track union,
its symbols lie in the first label and are reproduced by that
label's extension. The right edge is the same. This also proves
the assertion for a single vertex. Reading the resulting first
track from $H+2r+6l$ sites before the start to the same distance
after the end suffices to recover the stored labels.

Now consider a closed walk of $k$ edges. A crossing of an identical
transfer boundary means an edge joining the two different layers
of that transfer, in either direction. Every edge crosses at most
one of these boundaries. Choose a boundary with at most $k/q$
crossings and place the identification there. More explicitly, at
every layer of the identical string on the final side of this
boundary, read the stored primary windows as $y$, with the smaller
$x$ windows inferred by $g^{-1}$. On its initial side read them as
$x$, with the smaller $y$ windows inferred by $g$. This gives the
same chart on both ends of every uncut edge, with the usual
change of one extent allowed elsewhere in the construction.
Indeed, for an identical transfer from layers $(A,B)$ to
$(A',B')$ the only mixed incidences are $A'\to B$ and $B\to A'$.
During the first split a grouping can also give $B\to B$,
and during the second it can give $A'\to A'$. These last two
kinds of edges are each within a single layer and record two
consecutive half-edges of the unchanged presentation. Their
primary windows admit either interpretation.

If there are no crossings use the closed count. Otherwise delete
the crossing edges, leaving at most $k/q$ open paths. For fixed types
and durations their label choices are therefore bounded by
\[
   C^{1+k/q}\lambda^{n+2(H+2r+6l)k/q}
\]
where $n$ is the original duration. The deleted incidences have
at most the same polynomial multiplicity once their endpoint
labels and durations are given. The boundary can be chosen from
the types alone, or counted among the polynomial choices.
There is thus a polynomial $P$ independent of $k$ such that
\[
 \operatorname{tr}\bigl(\Delta(\alpha)^k\bigr)
   \le P(M)^k \lambda^{2(H+2r+6l)k/q}
                  (\alpha\lambda)^{mk}.
\]
The second factor is at most a constant to the power $k$.
Since $m$ is linear in $M$ and $\alpha\lambda<1$, this proves
the trace estimate. For a finite nonnegative matrix the limsup
of the $k$th roots of the traces of its powers equals its spectral
radius, by applying Perron--Frobenius on an irreducible component
of maximal radius along multiples of its period. This proves
Proposition~\ref{prop:path-sparse}.

\subsection{The effect of stabilizer normalization}

For an inert loop one can retain the small spectral and trace
bounds when normalizing its two total multipliers to the identity
by the blank-coordinate construction. Here are the estimates.
For a nonnegative matrix $T$ write
$\mathcal S(T)=\sum_{j\ge1} T^j$ when this converges.
Let $T=\Delta(\alpha)$, and let $U,V$ denote the total left
and right multipliers. Every partial product of the multipliers
on one side, minus the identity, is bounded in entrywise absolute
value at $\alpha$ by $\mathcal S(T)$. This holds also with the
absolute values taken on polynomial coefficients before evaluation,
and for inverse partial products. Indeed each expansion chooses
an ordered sublist of the multipliers, whereas the sum defining $\Delta$
allows all lists with repetition. In the notation $D=I-A$,
$U=I+DH$, $V^{-1}=I+HD$, the coefficients of $H$ in absolute
value evaluated at $\alpha$ are bounded by
$(I+\mathcal S(T))\mathcal S(T)$, using $H=D^{-1}(U-I)$.

Use $b=\lfloor m/2\rfloor$ in the normalization and write
$T'$ for the new matrix in the same maximum and sum convention.
Set $S=\mathcal S(T)$. For one term of a rectangular parameter
$K$ ending at a blank sink write $K_0$ for its unsigned value
at $\alpha$. The extra graphs contribute at most $K_0+TK_0$
and the moves at most $2K_0+TK_0$. Indeed the incoming list at
the sink is installed, then ungrouped to the pivot, which is
then deleted. This gives $(3I+2T)K_0$. For a source the bound
is $K_0(3I+2T)$, and between blanks it is $3K_0$. Reversing
a loop has the same cost. Every primitive loop restores the graph.

The upper-right parameters are $t^{-b}H,-t^{-b}VH$ and the
lower-left ones are $t^b I,-t^bU^{-1}$. A single similarity
removes both powers of $\alpha$ from the estimates.
Put $J=\operatorname{diag}(I,\alpha^{-b}I)$, $F(z)=7z/(1-z)^3$.
Then
\[
 JT'J^{-1}\le
 \begin{pmatrix}
 T &(3I+2T)(2I+S)(I+S)S\\
 (2I+S)(3I+2T)&3T
 \end{pmatrix}
 \le \begin{pmatrix}F(T)&F(T)\\6I+F(T)&F(T)\end{pmatrix}.
\]
Here the blank block uses the original factorization of $U$.
The last inequality follows coefficientwise from
$(2I+S)(3I+2T)\le 6I+7S\le 7(I+S)$.

Write $L(z)$ for the last two-by-two array with $z$ in place
of $T$ and $s=e^{-\eta M}$. Since $L(0)$ is strictly triangular,
the diagonal entries of $L(z)^k$ have zero constant term for $k\ge1$.
The trace bound on $T$ applies term by term. Using the eigenvalues
of $L(s)$ gives
\[
 \operatorname{tr}((T')^k)
 \le \operatorname{tr}(L(s)^k)
 \le 2\big(F(s)+\sqrt{F(s)(6+F(s))}\big)^k
 \le e^{-\eta' Mk}
\]
for some $\eta'>0$ and all large $M$, since $F(s)=O(s)$.
The same spectral radius argument applies. The normalized loop
has level at least $b$.

\section{Controlled contraction of elementary words}
\label{sec:volodin}

In Sections~\ref{sec:volodin}--\ref{sec:weighted} the letter $p$
when used as an auxiliary coordinate is local and independent
of the alphabet. The metric argument below develops the path and
rounding methods of \cite{BKR} and \cite[Lemmas 10.1--10.3]{BBBD}.
We need a contraction of a prescribed word that controls all
intermediate partial products, also for growing matrix sizes.

Write $R=\mathbb Z[t]$ and $J_b=t^bR$. For polynomials with real
coefficients put $\|f\|=\sum_j|f_j|\alpha^j$ with $0<\alpha<1$
fixed. The norm of a vector or matrix is the sum of the norms of its
entries. An elementary letter $x_{ij}(a)$ represents $I+a e_{ij}$
with $i\ne j$. Products are read from left to right. Put
$[x,y]=xyx^{-1}y^{-1}$. For a unital associative coefficient ring we use the usual
Steinberg group. In every case we use the relations
\begin{align*}
 x_{ij}(a)x_{ij}(b)&=x_{ij}(a+b),\\
 [x_{ij}(a),x_{hl}(b)]&=1 &&(i\ne l,\ j\ne h),\\
 [x_{ij}(a),x_{jl}(b)]&=x_{il}(ab) &&(i,j,l\text{ distinct}).
\end{align*}
For a possibly nonunital subring $J\subset R$, the group with these
generators and relations for $a,b\in J$, in rank $d$, is denoted by
$\operatorname{St}_d(J)$. A word at level $b$ uses only signed
monomials $\pm t^j$ with $j\ge b$. A move inserts or cancels an
inverse pair, commutes two commuting letters as above, or interchanges
a pair of the third type with the indicated correction. All moves
can be reversed. In particular same-root letters commute. These moves
present the indicated group for $J=J_b$. Indeed, split a polynomial
into signed monomials, commute and cancel within each root for the
first relation, and distribute an interchange across both lists for
the other two. In the third relation the correction commutes with
both lists.

\begin{theorem}\label{thm:volodin}
Let $k\to\infty$, let $d\ge5$ with $d^2\alpha^k\to0$, and let
$W$ be any finite level-$48k$ word in rank $d$ with matrix $I$.
Suppose
\[
 \varepsilon=\max_{P\ \mathrm{prefix\ matrix\ of}\ W}\|P-I\|\longrightarrow0.
\]
Then $W$ contracts to the empty word by level-$k$ moves in rank at
most $d+4$. Every intermediate word has all prefix matrices within
$O(\varepsilon+\alpha^k)$ of $I$. The bound is independent of the
length of the word and of the number of moves.
\end{theorem}

The proof separates algebraic triviality at a smaller level from
the control of intermediate matrices. For the second step we adapt
the path approximation of \cite[Section 10]{BBBD}. We compare three simultaneous
approximations and check invariance under elementary word relations.
In particular we do not require a bound on the intermediate
matrices in the algebraic step.

\subsection{The algebraic step}

We first record the calculation of the relative obstruction. We use
the usual algebraic $K$-groups of a pair, with their natural long
exact sequence.

\begin{lemma}\label{lem:vol-relative}
The map $K_2(R,J_{2b})\to K_2(R,J_b)$ is zero for $b\ge1$.
\end{lemma}
\begin{proof}
For $b=1$ the target vanishes by homotopy invariance.
For general $b$ put $R_b=R/J_b$. Homotopy invariance over the
regular ring $\mathbb Z$ \cite[Section 6, Theorem 8 and corollary]{Q}
gives $K_i(R)=K_i(\mathbb Z)$ via constants for $i=2,3$.
The maps to $K_i(R_b)$ are split injections by evaluation at zero.
Exactness therefore gives natural identifications
\[
 K_2(R,J_b)=\operatorname{coker}(K_3(\mathbb Z)\to K_3(R_b))
          \simeq K_3(R_b,(t)).
\]
By \cite[Theorem A(i), $i=1$]{AGH} this group is free abelian of
rank $b-1$. It suffices to
check the transition rationally. Goodwillie's relative Chern
character theorem for nilpotent ideals \cite[Main Theorem]{Goodwillie} identifies the rational group
with $HC_2(B_b,(t))$ for $B_b=\mathbb Q[t]/t^b$. The split quotient $f:R_b\to\mathbb Z$ has nilpotent kernel.
In the cofiber indexing of \cite[p.~348]{Goodwillie} use
$K_4(f)$ and $HC_3(f)$, respectively $K_3$ and $HC_2$ in
the fiber indexing here. Rationalizing
the cyclic complex over $\mathbb Z$ gives the one over $\mathbb Q$.

For clarity, use the grading by polynomial degree. In the relative
Connes sequence $HC_0(B_b,(t))\to HH_1(B_b,(t))$ is the differential
$(t)\to\Omega^1_{B_b/\mathbb Q}$, an isomorphism. It follows that
$HC_1(B_b,(t))=0$ and $HH_2(B_b,(t))\to HC_2(B_b,(t))$ is an
isomorphism. For the weights compare \cite[Proposition 5.4.15]{LodayCH}.
The two-periodic bimodule resolution of $B_b$ has first
maps multiplication by $x-y$ and by
$\sum_{i=0}^{b-1}x^iy^{b-1-i}$ in $\mathbb Q[x,y]/(x^b,y^b)$.
Exactness follows by multiplying the two elements and counting
dimensions of their principal ideals, $b^2-b$ and $b$.
The degree-two generator has weight $b$. After tensoring over the
enveloping algebra the degree-two differential is multiplication
by $bt^{b-1}$ and the adjacent differentials are zero. Thus the
weights in $HH_2$ are $b+1,\ldots,2b-1$. The transition from $2b$
preserves the grading and has disjoint source and target weights.
Equivalently, the substitution $t\mapsto 2t$ acts on weight
$j$ by $2^j$, and the reduction map commutes with this substitution.
Consequently the rational transition vanishes. Torsion-freeness of the
target alone now gives integral vanishing.
\end{proof}

The following row and column calculation is related to
van der Kallen's presentation \cite{vdK}. We give the argument
because our parameters have divisibility and support conditions
and our coefficient rings need not have units.

For an auxiliary coordinate $p$ outside the first $d$ coordinates put
\[
 X_p(v)=\prod_{i=1}^d x_{ip}(v_i),\qquad
 Y_p(z)=\prod_{i=1}^d x_{pi}(z_i),\qquad
 T_p(v,z)=[X_p(v),Y_p(z)] .
\]
Here $v$ is a column, $z$ a row, and we use $T_p$ only when $zv=0$.
Its matrix is $(I+vz)\oplus I$. A letter on the coordinates outside
$q$ acts by conjugation on $X_q$ by its matrix and on $Y_q$ by
the inverse matrix on the right. This follows from the displayed
relations, with extra zero coordinates inserted in the column or
row if needed. Thus for $q\ne p$, conjugation by $T_p(v,z)$ carries
$T_q(w,y)$ to $T_q((I+vz)w,y(I-vz))$.

\begin{lemma}\label{lem:vol-transfer}
Work over $J_a$ with two auxiliary coordinates $p,q$. Whenever
$v,z,s$ have entries in $J_a$ and $zv=0$,
\[
 T_p(v,sz)=T_q(sv,z)\quad(p\ne q).
\]
For pairs with $v$ or $z$ in $J_{2a}$, the symbol is additive
in either argument when the other argument is fixed and annihilates
both summands, provided each summand pair has this depth.
If a third auxiliary is available, the value on such pairs is
also independent of the auxiliary.
\end{lemma}
\begin{proof}
By the relations $[X_p(v),Y_q(z)]=1$ since all corrections have
the same root and their sum is $-zv$. Conjugate by $x_{pq}(s)$ to
get
\[
 [X_p(v)X_q(-sv),\, Y_q(z)Y_p(sz)]=1.
\]
The pair on coordinate $p$ commutes with the pair on $q$ across
the two coordinates, since the scalar pairings are zero. Thus
$T_p(v,sz)=T_q(-sv,z)^{-1}$. The latter commutator commutes with
its two factors, being equal to the inverse of a word supported on
the opposite pair. Hence changing the sign of its first argument
inverts it. This proves the formula.

When either vector is in $J_{2a}$, move a factor of $t^a$
from it to the other vector by this formula. This writes the
symbol on $q$ with the same matrix. In particular, for fixed $z$
with $zv_1=zv_2=0$, the first commutator on $q$ centralizes
$X_p(v_2)$, since $(I+v_1z)v_2=v_2$. Interchanging the roles
of the summands proves column additivity by expanding the
commutator of the sum. The same argument on rows works for
fixed $v$. If there is a third auxiliary, transfer the factor
back to the original vector on that auxiliary. This gives the
last assertion.
\end{proof}

\paragraph{A calculation with doubles.}
Here is the passage from relative $K_2$ to an ordinary Steinberg
word used twice below. For a unital ring $A$ with ideal $I$, put
$D(A,I)=A\times_{A/I} A$ and let $N$ be the kernel of the first
projection $\operatorname{St}(D(A,I))\to\operatorname{St}(A)$
in the stable group. Let $C(A,I)$ be the normal subgroup of $N$
generated by
\[
       [x_{ij}((0,u)),x_{hl}((v,0))]\qquad(u,v\in I).
\]
The relative Steinberg group is $N/C(A,I)$. Its kernel under the
second matrix projection is $K_2(A,I)$ and the map to $K_2(A)$
on this kernel is induced by the second Steinberg projection.
This is the Keune--Loday description, with the homotopy fiber
comparison in \cite[III.5.7 and IV.1.11, Relative groups]{Wei}.
See also \cite{Keune,LodayRel} and \cite[Appendix A2]{Vorst}.
The change of coordinates from the augmented ring to the double
is $(r,x)\mapsto(r,r+x)$. In particular $(v,-v)$ becomes $(v,0)$.

Suppose a ring map $\phi:A\to A'$ takes $I$ into $(I')^2$ for
an ideal $I'\subset A'$. The induced map of stable Steinberg groups
of the doubles kills $C(A,I)$. Indeed, write $\phi(u)=\sum_s a_s b_s$
with $a_s,b_s\in I'$. Choose $q$ outside $\{i,j,h,l\}$. Then
\[
 x_{ij}((0,\phi(u)))=
 \prod_s[x_{iq}((0,a_s)),x_{qj}((0,b_s))].
\]
Each of the two roots in each commutator commutes with
$x_{hl}((\phi(v),0))$. They cannot be opposite roots, and every
possible correction has zero parameter by componentwise multiplication.
This proves the claim on the generators and hence on their normal
closure. This last calculation needs no preservation of units,
since all maps are given on the root presentation.

\begin{proposition}\label{prop:vol-deep}
Any word with letters in $J_{12a}$ in rank $d\ge5$ and matrix $I$
is trivial in $\operatorname{St}_{d+2}(J_a)$.
\end{proposition}
\begin{proof}
Put $b=3a$ and $D_m=D(R,J_m)$. Lift each letter $x_{ij}(c)$
to $x_{ij}((0,c))$ in $D_{4b}$. Its first projection is trivial
letter by letter and the second matrix of the word is the identity.
Lemma~\ref{lem:vol-relative} puts its image in $C(R,J_{2b})$
at the next stage. Since $J_{2b}=J_b^2$, the calculation above
kills this image in $\operatorname{St}(D_b)$.
This proves stable triviality in $D_b$. The ring $D_b$ is commutative
Noetherian of dimension two, being finite integral over the diagonal
copy of $R$. Injective stability for $K_{2,d}$ holds for $d\ge5$
by the Bass stable rank bound and the Suslin--Tulenbaev theorem \cite{Bass,ST} as detailed in Section~\ref{sec:sparse} below. Thus the lifted word is
trivial in $\operatorname{St}_d(D_b)$.

We give the descent to the nonunital presentation. Write $u=t^a$,
and for $g\in \operatorname{GL}_d(R)$ put $v_i=g e_i$ and
$z_j=e_j^{\mathsf T}g^{-1}$. Set
\[
 S^g_{ij}(c)=T_p(u v_i,(c/u)z_j),\qquad c\in J_b.
\]
Use two auxiliaries $p,q$. By Lemma~\ref{lem:vol-transfer}
the same symbol can be written $T_q(u^2v_i,(c/u^2)z_j)$.
Conjugate on $q$ while leaving the conjugated symbol on $p$.
Commuting roots fix one another's vectors. For a consecutive
pair $ij,jl$, conjugation of the second by the first adds
$ucv_i$ to its column. The identity
\[
 T_p(urv_i,(f/u)z_l)=T_q(u^2rv_i,(f/u^2)z_l)
                   =T_p(uv_i,(rf/u)z_l)
\]
holds for $r\in R,\ f\in J_b$, by transfer with $u$ and $ur$.
Both scalars are in $J_a$ and $f/u^2\in J_a$. Thus for $r=c$
the extra factor is $S^g_{il}(cf)$ by column additivity.
Together with row additivity this gives all three relations for
fixed $g$.

Read any word in the double starting with $g=I$. At a letter
$x_{ij}((r,r+c))$, record $S^g_{ij}(c)$ and replace $g$ by
$g(I+r e_{ij})$. This rule respects the relations. Indeed for
the same root the two defining vectors are fixed by the update,
and commuting roots likewise leave the other pair fixed. In the
third relation use pairs $(r,r+c)$ and $(s,s+f)$ and suppress the
initial superscript $g$. The records before and after the interchange
are respectively
\begin{align*}
 &S_{ij}(c)S_{jl}(f)S_{il}(rf),\\
 &S_{jl}(f)S_{ij}(c)S_{il}(-sc)S_{il}(rf+sc+cf).
\end{align*}
The first extra factor uses the column update $urv_i$ and
the same transfer identity for an arbitrary $r$. The second
line uses $z_j\mapsto z_j-s z_l$. The two records agree by the
relations just proved and the final running matrices agree.
Inverse pairs give inverse records by the same-root rule.
For the lifted word $g$ stays $I$ and each record is exactly
$x_{ij}(c)$ by the third relation. Triviality follows.
\end{proof}

\subsection{Small words and conjugation}

Put $n=d+2$, $\eta=\alpha^k$, $\delta=\eta^3$, and reserve two
further auxiliary coordinates $p,q$. A word is called small if
its prefix matrices differ from identity by $O(\eta)$, uniformly
in all indices. We use
\[
 1+\|AB-I\|\le(1+\|A-I\|)(1+\|B-I\|),\qquad
 \|A^{-1}-I\|\le\frac{\|A-I\|}{1-\|A-I\|}.
\]
The second estimate applies when $\|A-I\|<1$. Thus any subword of
a small word is small. A small homotopy is a finite sequence of
level-$k$ moves through small words with one uniform constant.

Expand polynomial rows and columns in a fixed order without
cancellation into signed monomials. A bounded number of rows and
columns of norm $O(\eta)$ have total sum of letter norms $O(\eta)$.
All the manipulations of such bounded products in
Lemma~\ref{lem:vol-transfer} are small when the vectors, the scalar
and any vectors after division used there have norm $O(\eta)$.
Indeed reordering and cancelling do not increase the sum of norms.
Splitting an addition in reverse uses at most the sum of the norms
of the two summands. In interchanging a column on $p$ with a row
on $q\ne p$ the total correction has sum of letter norms at most
the product of the two initial norms, before cancellation.
Corrections commute with the crossed letters. The same estimate
applies to an elementary shear acting on a row or column.
The commutator identities in the proof involve only a bounded number
of insertions of the displayed words and their inverses. These
estimates use the sums over entries, so no factor depending on $n$
occurs. Dividing a vector by $t^k$ costs a factor $\eta^{-1}$.

Use lists $B$ of commutators $T_p(v,z)$ and their literal inverses,
where $v,z$ are supported on the first $n$ coordinates, in
$J_{2k}$ and of norms $O(\eta^2)$. Write $|B|$ for the matrix on
the first $n$ coordinates. For $g\in\operatorname{GL}_n(R)$ let
$C_gB$ replace each pair by $(gv,z g^{-1})$, preserving the
inverse signs. Thus $C_g C_h B=C_{gh}B$ and $C_g$ respects literal
inversion of lists. When $\|g-I\|=O(\eta)$ and $B$ is small, $C_gB$
is small. At the ends of commutators this follows by matrix
conjugation, and inside a commutator it follows from the bounds on
the two vectors.

\begin{lemma}\label{lem:vol-slide}
For any two small lists $B,V$ of this form, there is a small
homotopy
\[
 B V\ \simeq\ V\, C_{|V|^{-1}} B .
\]
The bound depends only on the uniform estimates for the two lists.
\end{lemma}
\begin{proof}
Switch the commutators of $B$ one at a time by
\[
      T_p(v,z)=T_q(t^{-k}v,t^k z)
\]
using $x_{qp}(t^k)$, leaving $V$ on $p$. The new column and
row have norms $O(\eta)$ and $O(\eta^3)$ and degrees at least $k$.
Pass each factor through $V$ one monomial letter at a time.
For $a,b\ne q$, the two rules are
\begin{align*}
 X_q(w)x_{ab}(c)&=x_{ab}(c)X_q(w-cw_b e_a),\\
 Y_q(y)x_{ab}(c)&=x_{ab}(c)Y_q(y+c y_a e_b^{\mathsf T}).
\end{align*}
Collect after every step. At a prefix of $V$ with matrix $L$
the transported vectors are $L^{-1}t^{-k}v$ and $t^kzL$,
possibly with a component on $p$. Their bounds are uniform by
smallness of $V$, and the $p$ components vanish at the end.
Pass the four factors of a commutator or its inverse in order
from right to left.

Pass the commutators of $B$ from right to left by this procedure.
At each stage there are an initial segment of $B$, at most one
commutator being moved through the two pieces of $V$, and a terminal
segment of the transformed list. All these segments have the
asserted bounds by the subword estimate. Finally reverse the
transfer on each transformed commutator, returning to $p$ with
vectors $|V|^{-1}v,z|V|$. The number of pieces at any stage is
bounded independently of the lengths of the two lists.
\end{proof}

\subsection{Rounding along the parameter interval}

We include the estimate for varying rank. If
$M\in t^{4k}M_n(\mathbb R[t])$, $\det(I+M)=1$ and
$\|M\|\le2\delta$, there is a list $D$ as above with
\begin{equation}\label{eq:vol-round}
 \big\||D|^{-1}(I+M)-I\big\|<\delta/4,\qquad
 \|v\|,\|z\|\le2\eta^2,\qquad
 \sum_D\|v\|\|z\|\le18\delta .
\end{equation}
Indeed the terms of degree at least two in the determinant expansion
have norm at most $\sum_{j\ge2}\|M\|^j$, so
$\|\operatorname{tr}M\|=O(\delta^2)$. Round all entries except the
last diagonal entry coefficientwise to integers, setting that
entry by the trace-zero condition. For the resulting $N$,
\[
 \|M-N\|\le O(\delta^2)+\frac{n^2\eta^4}{1-\alpha}=o(\delta).
\]
Write $N$ as a sum using off-diagonal units and
\[
 e_{ii}-e_{nn}=(e_i+e_n)(e_i^{\mathsf T}-e_n^{\mathsf T})
                  + e_{in}-e_{ni},\qquad i<n.
\]
Split each scalar coefficient into signed monomials $\pm t^h$,
putting $t^{2k}$ on the column and $\pm t^{h-2k}$ on the row.
All pairs are orthogonal. Their norm products sum to at most
$6\|N\|\le18\delta$. Take $D$ to be the corresponding product of
commutators. Its matrix differs from $I+N$ by $O(\delta^2)$ by
expanding the product, proving \eqref{eq:vol-round}. The same
expansion shows that every prefix of such a list ending at a
commutator has distance $O(\delta)$ from $I$.

Now let $F=F_1\cdots F_l$ be any rank-$n$ word at level $4k$
with matrix $I$. There is no assumption on its prefix matrices
$P_i$. A list of approximations $A$ consists of $Q_0^A=I$,
lists $D_i^A$ satisfying the two vector bounds and the sum bound in
\eqref{eq:vol-round}, and $Q_i^A=Q_{i-1}^A|D_i^A|$. It is valid at
$s\in[0,1]$ if
\begin{equation}\label{eq:vol-valid}
 \big\|(Q_i^A)^{-1}P_i(st)-I\big\|<\delta
 \qquad(0\le i\le l).
\end{equation}
The validity sets are relatively open and cover the interval.
Indeed, given an approximation at $i-1$, the next matrix to
approximate is $(Q_{i-1}^A)^{-1}P_i(st)$, of distance less than
$2\delta$ from $I$ since $\|F_i(st)-I\|\le\eta^4$.
Its difference from $I$ has order at least $4k$ and its
determinant is one. Apply \eqref{eq:vol-round} successively, giving
even the error bound $\delta/4$. At $0$ choose the empty lists and
at $1$ choose the exact lists. For $F_i=x_{hj}(\pm t^b)$ the
latter consist of the single commutator with vectors $t^{2k}e_h$
and $\pm t^{b-2k}e_j^{\mathsf T}$.

For two approximations $A,B$ valid at some common point set
\[
 H_i^{AB}=(Q_i^A)^{-1}Q_i^B,\qquad
 W_0^{AB}=\varnothing,\qquad
 W_i^{AB}=W_{i-1}^{AB}
       C_{(H_{i-1}^{AB})^{-1}}\big((D_i^A)^{-1}\big)D_i^B .
\]
The matrices $H_i^{AB}$ and their inverses are within $3\delta$
of $I$, by \eqref{eq:vol-valid} with the same $P_i(st)$.
Induction gives $|W_i^{AB}|=H_i^{AB}$. Every $W_i^{AB}$ is small
with one uniform bound. Indeed at every completed step we have
the direct estimate on $H_j^{AB}$, and inside the next step the
two lists are bounded by \eqref{eq:vol-round} and conjugation.
In particular no estimate for $P_i(st)$ enters this bound.
Lemma~\ref{lem:vol-slide}, applied in reverse, gives
\begin{equation}\label{eq:vol-peel}
 W_i^{AB}\simeq (D_i^A)^{-1}W_{i-1}^{AB} D_i^B
\end{equation}
by a small homotopy.

\begin{lemma}\label{lem:vol-three}
For three lists of approximations valid at a common point,
\[
 W_i^{AB} W_i^{BC}\simeq W_i^{AC}
\]
by a small homotopy, uniformly in $i$.
\end{lemma}
\begin{proof}
Put $U=W_{i-1}^{AB}, V=W_{i-1}^{BC}, h=|U|, g=|V|$, and
abbreviate $D_i^A,D_i^B,D_i^C$ to $D_A,D_B,D_C$. By
Lemma~\ref{lem:vol-slide} the product
\[
 U C_{h^{-1}}(D_A^{-1})D_B V C_{g^{-1}}(D_B^{-1})D_C
\]
is homotopic through small words to
\[
 UV C_{(hg)^{-1}}(D_A^{-1})
       C_{g^{-1}}(D_B) C_{g^{-1}}(D_B^{-1})D_C .
\]
Cancel the inverse lists. It remains to replace the initial $UV$
by $W_{i-1}^{AC}$, which gives the desired result inductively,
starting with the empty words. The induction acts on an initial
segment with no word on its left. The unaltered suffix starts at
exactly the same matrix after every move. More explicitly, it is
the sequence of defining increments of $W_i^{AC}$ after the
current index, each starting at the corresponding $H_j^{AC}$.
Thus the direct bounds above apply to all its prefixes at every
depth of the induction.
\end{proof}

\subsection{Invariance and contraction}

Choose a partition of $[0,1]$ and one approximation valid on each
closed subinterval, beginning and ending with the specified
approximations. Such partitions exist by compactness and openness.
For the sequence $A_0,\ldots,A_m$ define
\[
 \mathcal L(F)= W_l^{A_0 A_1} W_l^{A_1 A_2}\cdots W_l^{A_{m-1} A_m}.
\]
This is a small loop. At each junction its matrix equals $Q_l^{A_j}$,
which is within $2\delta$ of $I$ because $P_l=I$. It is independent
of the choices up to small homotopy. Indeed $W_i^{AA}$ freely
cancels, so one can pass to a common refinement. Changing one
approximation on a subinterval preserves the homotopy class by
Lemma~\ref{lem:vol-three} at the two boundary points. For neighbors
$A,C$ and replacement $B\mapsto B'$ first expand $W_l^{BC}$ as
$W_l^{BB'}W_l^{B'C}$ at the right boundary, then combine
$W_l^{AB} W_l^{BB'}$ at the left boundary. All unchanged prefixes
retain their estimates.

Suppose $F$ changes by a single level-$4k$ move. We show that
$\mathcal L(F)$ changes by a small homotopy. The changed portions
on either side have at most five letters and the same matrix.
Approximate the two words simultaneously, with matching lists
before and after those portions. At an interior parameter value,
use the sharper error $\delta/4$ up to their common start, hold
the approximation constant through both portions, and continue
from their common end. This is valid since the intervening
matrices are products of at most five shears of norm at most
$\eta^4$ in the difference from $I$. Use empty lists there, also
if one portion is empty. At $0$ and $1$ use the prescribed lists.
These simultaneous choices are valid on neighborhoods, so a
common partition exists.

For each transition between successive approximations the initial
$W$ before the changed portion agrees, and the increments after it
agree since the two end matrices of the approximating portions
match on both sides. Apply \eqref{eq:vol-peel} at most five times
on the changed portion. This leaves the inverse of the first
approximating portion, the common initial $W$, and the second
approximating portion in that order. Each approximating portion
is empty or is the exact list at $1$. The exact lists on both
sides of the move are related by replacing each commutator by its
single elementary letter, performing the move, and restoring the
commutators. This is a small homotopy. Reverse the peeling on the
other side. The bounded number of surrounding pieces and the
unchanged start of each suffix give uniform bounds throughout.
This proves the assertion for a single move, hence for any finite
sequence of moves, since each homotopy has the same uniform bound.

Finally assume the original prefixes satisfy $\|P_i-I\|\le
\varepsilon=o(1)$. Then
$\|P_i(st)-I\|\le\varepsilon$ and
$\|Q_i^A-I\|=O(\varepsilon+\delta)$ for every valid approximation.
Use \eqref{eq:vol-peel} repeatedly to replace $W_l^{AB}$ by
\[
 (D_1^A\cdots D_l^A)^{-1}(D_1^B\cdots D_l^B).
\]
In the full word the prefix just before the active $W_i^{AB}$
has matrix $Q_l^A(Q_l^A)^{-1}Q_i^A=Q_i^A$. Immediately after it
the prefix matrix is $Q_i^AH_i^{AB}=Q_i^B$. The remaining suffix
therefore runs through $Q_j^B$, with the individual prefix estimates
inside each increment. These starting matrices stay unchanged
through each local homotopy.
Consequently this whole homotopy has prefix bound
$O(\varepsilon+\eta)$, independently of $l$. Telescoping adjacent
inverse lists leaves the exact lists at $1$, which reduce to the
original letters by the third relation, with the same bound.

\begin{proof}[Proof of Theorem~\ref{thm:volodin}]
Apply Proposition~\ref{prop:vol-deep} with $a=4k$. It supplies a
finite level-$4k$ contraction in rank $n=d+2$ without norm control.
The construction of $\mathcal L$ changes each of its moves to a
small homotopy in rank $n+2$. The empty word has empty lift.
The preceding paragraph relates the original word to its lift
with the asserted prefix bound. This gives the required contraction.
\end{proof}

\section{Elementary contraction with prescribed path lengths}
\label{sec:sparse}

Here $R=\mathbb Z[t]$. A graph with positive integral lengths specifies
allowed scalar letters as follows. We may use several coordinates of
each vertex type. For distinct coordinates of types $i,j$, the
coefficient of a letter must lie in $t^{d_{ij}}R$, where $d_{ij}$
is the minimum length of a \emph{nonempty} path from $i$ to $j$.
An absent path specifies the zero ideal. The nonempty-path convention
applies also to two different coordinates of the same type. We take
the three Steinberg relations of Section~\ref{sec:volodin} with
these supports. Concatenation ensures that the correction in each
interchange is allowed. Splitting polynomials into signed monomials
works exactly as for a uniform level.

\begin{proposition}\label{prop:sparse}
Let $H$ be a finite timed graph on $V$ with no self-edges and distinguished vertices
$V_0\subset V$. Take integers $k\ge1$ and $h_i^-,h_i^+\ge6k$
for $i\in V$. Every edge of $H$ has length at least $6k$.
Assume for each edge $i\to j$ in $H$ that every path in $H$ from
$j$ to $i$ has length at least $h_j^-+h_i^+$. Also assume every
nonempty return to $i$ in $H$ has length at least $h_i^-+h_i^+$.

Add one vertex $o$ and edges $i\to o$, $o\to i$ of respective lengths
$h_i^-,h_i^+$. Subdivide every edge of this augmented graph once,
with both pieces of length at least $3k$. Add a loop of length $3k$
at $o$. Call the resulting graph $G$. Finally replace the outgoing
edges of each $i\in V(G)$ by
\[
 i\xrightarrow{k}p_i\xrightarrow{k}q_i,\qquad
 q_i\xrightarrow{\,d-2k\,}j\quad\text{for each old edge }
 i\xrightarrow{d}j.
\]
Call this last graph $G^*$. Use five coordinates of each type $i$
in $G$, one of type $p_i$, and one of type $q_i$.
There is just one auxiliary pair $p_i,q_i$ for each vertex $i$ of $G$,
shared by its five block coordinates.

Let $W$ be an elementary word with matrix $I$ on $V_0$. Suppose
each letter $x_{ij}(\pm t^n)$ has a supporting path from $i$ to $j$
in $H$ of length at most $n$ passing through an intermediate vertex
different from $i,j$. Then $W$ contracts by the allowed moves for
$G^*$. The original coordinates are the first copies of their types.
\end{proposition}

For example, let $g_i$ be the shortest return length at $i$ in $H$,
or any positive finite number in the absence of returns. We may
take $h_i^-\le\epsilon g_i$, $h_i^+\le(1-2\epsilon)g_i$,
provided the lower bounds above hold, if the length of each edge is
at most $\epsilon$ times the length of every closed walk using it.
Indeed, for an edge followed by a return path of combined
length $D$, both endpoint return lengths are at most $D$, and the
return path alone has length at least $(1-\epsilon)D$.
Different supporting paths may share initial segments.

\subsection{The ring with unrestricted hub coefficients}

Use first the graph $H$ with the two arms per vertex, before inserting subdivision vertices. Form a unital subring $S$ of $M_{V\cup\{o\}}(R)$
whose entries off the diagonal are the allowed path ideals and whose
diagonal entries are the sums of those ideals with $\mathbb Z$.
At $oo$ put the entire ring $R$. Let $e=e_{oo}$ and $J=SeS$.
Put $a_i=d_{io}$, $b_i=d_{oi}$ for $i\ne o$ and $a_o=b_o=0$.
A path through $o$ has minimum length $a_i+b_j$ from $i$ to $j$,
allowing trivial legs at $o$. For $i\ne o$ the shortest return
length is $a_i+b_i$, since any return avoiding $o$ has length
at least $h_i^-+h_i^+\ge a_i+b_i$. Thus $J_{ij}=t^{a_i+b_j}R$.
The multiplication map
\[
 Se\otimes_R eS\longrightarrow J
\]
is an isomorphism, entry by entry. In particular $J$ is projective
as a right $S$-module, since $Se$ is finite free over $R$ and $eS$
is projective over $S$. Write $C=S/J$. Its nonhub diagonal entries
are $\mathbb Z$ by the return hypothesis. For every edge $i\to j$
of $H$ one has $C_{ji}=0$. In fact every return path avoiding the
hub has length at least $h_j^-+h_i^+\ge a_j+b_i$, and every return
path through the hub has length at least $a_j+b_i$.

The shortest routes to and from the hub can be shorter than
the individual arms. Throughout we use the actual minima $a_i,b_i$.
We use the following consequence of additivity.
\begin{equation}\label{eq:sparse-k2}
 K_2(S)\longrightarrow K_2(C)\oplus K_2(M_{V\cup\{o\}}(R))
 \quad\text{is injective}.
\end{equation}
Here the maps are induced by the quotient and by entrywise inclusion.
For a finitely generated projective right $S$-module $P$ the natural
sequence
\[
 0\longrightarrow Pe\otimes_R eS
   \longrightarrow P \longrightarrow P\otimes_S C\longrightarrow0
\]
is exact, by the displayed multiplication isomorphism, first for
free modules and then for summands. The last term, viewed over $S$,
has projective dimension at most one. The same holds for every
finitely generated projective $C$-module by taking summands of
finite free $C$-modules. All rings here are Noetherian, being
finite over the central $\mathbb Z[t^N]$ for sufficiently large $N$,
or quotients of such rings. Write $H(P)=Pe$, $T(L)=L\otimes_R eS$
and $Q(P)=P\otimes_S C$. These are exact functors on the appropriate
projectives. In particular $Pe$ is a summand of a finite sum of
copies of the free $R$-module $Se$. Let $U$ denote restriction
from projective $C$-modules to $S$-modules with finite resolutions
by finitely generated projectives. Quillen resolution identifies
the $K$-groups of this last exact category with those of $S$.
Additivity for the displayed sequence \cite[Sections 3--4]{Q}
therefore gives
\[
              1_{K_2(S)}=T_* H_*+ U_* Q_* .
\]
Let $M$ be the full matrix ring. Extension to $M$ followed by
Morita equivalence is a left inverse to $T_*$, since
$(L\otimes_R eS)\otimes_S Me\simeq L\otimes_R eMe\simeq L$.
If both images of $x\in K_2(S)$ in \eqref{eq:sparse-k2} vanish, first $Q_*x=0$,
then $x=T_*H_*x$, and the left inverse gives $H_*x=0$.
This proves \eqref{eq:sparse-k2}.
Compare the general idempotent-ideal splitting
\cite[Corollary 1.3]{CX}. We have specified the two maps because
we need their particular values on our class.

\subsection{Vanishing of the stable class}

Factor each original letter $x_{ij}(c)$ through a specified intermediate
vertex $v$ on its supporting path, writing $c=ab$ with $a$ the
monomial of the first part and $b$ carrying the remaining degree
and sign. In $\operatorname{St}_5(S)$ use the word obtained by
replacing this letter with
\begin{equation}\label{eq:sparse-split}
 [x_{12}(a e_{iv}),x_{21}(b e_{vj})].
\end{equation}
Its elementary matrix is the original shear in the first block
because $i\ne j$. Indeed, if $X=a e_{iv}$ and $Y=b e_{vj}$ then $YX=0$.
Multiplication gives the block diagonal matrix
$\operatorname{diag}(I+XY,I,I,I,I)$. Thus it is the full word
that lies in the kernel of the matrix map and represents a class in $K_2(S)$.
The second image in \eqref{eq:sparse-k2} vanishes by evaluation at
$t=0$ and homotopy invariance for $\mathbb Z$, using Morita invariance \cite[III.5.6.1]{Wei}. Both entries in \eqref{eq:sparse-split} have positive
degree.

To check the first image we may use arbitrarily many block indices.
Choose distinct fresh indices $s_i$ for $i\in V$. Simultaneously move
the first-block coordinate of each original type $i$ to block $s_i$
by conjugation with the product over $i\in V_0$ of
\[
 x_{1s_i}(-e_{ii})\,x_{s_i1}(e_{ii})\,x_{1s_i}(-e_{ii}).
\]
On a column into block $2$ this acts by its matrix, and on a row out
of block $2$ by the inverse on the right, by the Steinberg relations.
The displayed conjugator sends the first-block column at $i$ to
the column at $(s_i,i)$ with sign $+1$, and the corresponding
row transforms by its inverse with the same sign. Thus the two
roots run from $s_i$ to $2$ and from $2$ to $s_j$, respectively.
Consequently \eqref{eq:sparse-split} becomes
$x_{s_i s_j}(c e_{ij})$. We now work in $\operatorname{St}(C)$.

Let $P$ be the sum of the off-diagonal corners of $C$. It is a
nilpotent ideal. Every product of positive path entries that returns
to its initial vertex vanishes, and every product of $|V|$ such
entries has a repeated vertex. For $i\ne j$ in $V$, abbreviate the
root on blocks $s_i,s_j$ with an entry $a\in C_{ij}$ by $X_{ij}(a)$.
We claim that $X_{ij}(a)$ and $X_{ji}(c)$ commute for all $a,c$
in these corners. By additivity take $a$ to be one monomial. If $t^n e_{ij}$ survives then $d_{ij}\le n<a_i+b_j$.
Take any simple path of length at most $n$ witnessing this
monomial, and place the surplus degree on its last edge.
Such a path exists by deleting cycles and it avoids the hub.
No factor along a subpath can vanish in the quotient, as the
whole product survives. Induct on the number of edges of the
witnessing path. For one edge the reverse
corner is zero. Otherwise write $a=a_1a_2$ by splitting off the
first edge $i\to v$ and put
\[
 x=X_{iv}(a_1),\qquad y=X_{vj}(a_2),\qquad z=X_{ji}(c).
\]
Since $C_{vi}=0$, $z$ fixes $y$ under conjugation. It takes $x$ to
$X_{jv}(ca_1)x$. The extra factor commutes with $x$ by the ordinary
relations and with $y$ by induction on the remaining path. Thus
$z$ fixes $[x,y]=X_{ij}(a)$.

It follows that the group generated by the $X_{ij}$ maps faithfully
to the elementary matrices. Indeed let $F_r$ be the subgroup
generated by roots with entries in $P^r$. Interchanging generators,
including opposing pairs by the preceding paragraph, shows that
$F_{r+1}$ is normal in $F_1$ and $F_r/F_{r+1}$ is abelian. Collect
one sum per root modulo $F_{r+1}$. For a word in $F_r$ with identity
matrix all these sums lie in $P^{r+1}$, as is seen by matrix
multiplication modulo that ideal. The word therefore lies in
$F_{r+1}$, and induction proves the assertion. This proves vanishing
in $K_2(C)$ and hence in $K_2(S)$.

The opposite-root check is necessary. On a directed four-cycle
with all edges of length $6k$ and $h_i^-=6k$, $h_i^+=12k$,
both corners between opposite vertices are
$t^{12k}R/t^{18k}R$. The argument does not require either of
these two corners to vanish.

\subsection{Removing constant terms and low hub powers}

For $m\le12k$ there is a surjection
\[
 S\longrightarrow B_m=\mathbb Z^V\times R/t^mR
\]
taking the diagonal constants away from the hub and reducing the hub
entry modulo $t^m$. All positive returns through a nonhub vertex
to the hub have length at least $12k$. Denote the kernel by $I_m$
and set $D_m=D(S,I_m)=S\times_{B_m}S$. In
\eqref{eq:sparse-split} lift each entry $c$ to $(0,c)$
in $D_{12k}$. These entries are allowed since the two factors
have positive degree and avoid the hub. The first projection is
trivial on each letter and the second matrix of the word is
the identity.

By the calculation with doubles in Section~\ref{sec:volodin},
the lifted word modulo $C(S,I_{12k})$ defines a class in
$K_2(S,I_{12k})$.
Its image in $K_2(S)$ vanishes by the preceding calculation.
The exact sequence
\[
 K_3(S)\longrightarrow K_3(B_m)\xrightarrow{\partial_m}
 K_2(S,I_m)\longrightarrow K_2(S)
\]
at $m=12k$ therefore gives a preimage $\xi\in K_3(B_{12k})$.
In the product decomposition
\[
 K_3(B_m)=K_3(\mathbb Z)^{V\cup\{o\}}
                    \oplus K_3(R/t^m R,(t)),
\]
the first part lifts by diagonal constants. The transition from
$12k$ to $6k$ kills the last part by Lemma~\ref{lem:vol-relative}
and its proof. Thus the image of $\xi$ in $K_3(B_{6k})$ lifts
to $K_3(S)$, so its boundary vanishes. By naturality the word
now belongs to $C(S,I_{6k})$ in $\operatorname{St}(D_{6k})$.

Now use the subdivided graph $G$ and form
$S',I'_m,D'_m$ as before,
still allowing all hub coefficients. We need only $m=3k$ for this
graph. A return to the hub through a different vertex has length
at least $12k$. The old ring embeds as a corner. Indeed subdivision preserves
lengths between old vertices, and a traversal of the hub loop can
be removed from a shortest path with distinct endpoints. For
a nonhub return the same deletion is possible, while the $oo$
corner already permits all polynomials. Extending both
components by zeros gives a homomorphism of doubles from level $6k$
to level $3k$ and induces a homomorphism of their Steinberg groups
by the root presentation. The corner map need not preserve
the unit. At this stage we use only additivity and multiplication
of entries in the defining relations. The naturality of the
relative sequence above was used before subdivision, with the
same unital ring $S$ at both levels. We have
\[
 I_{6k}\ \subset\ (I'_{3k})^2.
\]
Indeed, every allowed positive path between old vertices, except
the pure hub entry, splits through a new subdivision vertex into
two nonempty paths. A pure hub monomial of degree at least $6k$
splits into two of degree at least $3k$. Surplus degrees may always
be put on the last factor. The root calculation for doubles
therefore kills $C(S,I_{6k})$ in $\operatorname{St}(D'_{3k})$.
This proves stable triviality of the lifted word.

This double is a finite algebra over the central copy of
$\mathbb Z[t^N]$ for sufficiently large $N$. Indeed all vertices
have finite positive return times, and the double is a submodule of
a pair of full polynomial matrix rings over that Noetherian ring.
Bass's stable range theorem for finite algebras over a commutative
Noetherian ring \cite[(8.1) and Theorem 11.1]{Bass} gives
$\operatorname{sr}(D'_{3k})\le 2+1=3$. The associative-ring theorem
of Suslin and Tulenbaev \cite[Theorem 4.1 and Corollary 4.2,
Russian original, p.~137]{ST} gives injectivity of
$\operatorname{St}_n\to\operatorname{St}_{n+1}$ for
$n\ge\operatorname{sr}+2$. Every step from rank five onward
is therefore injective. Thus the lifted word is trivial in
$\operatorname{St}_5(D'_{3k})$.

\subsection{Descent to supported scalar letters}

We finish the proof of Proposition~\ref{prop:sparse}. Flatten the
five blocks into scalar coordinates $A=(a,i)$ with $1\le a\le5$
and $i\in V(G)$. In a block letter split the entries into scalar
components, so a component on $A=(a,i)$, $B=(b,j)$ has the form
$(r,r+c)$ with $r\in S'_{ij}$ and $c\in (I'_{3k})_{ij}$.
For checking the block relations it suffices to check ordinary
scalar interchanges and additivity on these components. Indeed
components of a single block root commute. For a consecutive
triple of distinct blocks only matching middle coordinates give
corrections, the corrections commute with both lists, and their
sums are the entries of the block product.

Put $u=t^k$. Take a running matrix $g\in\operatorname{GL}_5(S')$,
flattened over $R$, and write $v_A=g e_A$, $z_B=e_B^{\mathsf T}g^{-1}$.
For a component as above record the following word in the supported
group of $G^*$, then replace $g$ by $g(I+r e_{AB})$.
\[
 L^g_{AB}(c)=T_p(u v_A,(c/u)z_B),\qquad
       p=p_i.
\]
We shall check each relation starting at an arbitrary running
matrix. Since its two sides give the same final matrix, this
will also verify substitutions inside longer words.

The column and row in $T$ are indexed just by the five flattened
blocks. The column has legal support since one can append $i\to p_i$
to an incoming path, allowing also an empty path at $i$.
The matrix entries of $(I'_{3k})_{ih}$ are precisely the positive
path ideals from $i$ to $h$ in $G$, including the hub loop. Thus
$c z_B$ has such entries, since $I'_{3k}$ is a two-sided ideal.
Starting the paths at $p_i$ permits division by $u$, and starting
them at $q_i$ permits division by $u^2$. This verifies all supports
even for arbitrary low powers at the hub in $g$ or $g^{-1}$.

The proof of Lemma~\ref{lem:vol-transfer} gives
\[
 T_p(v,s z)=T_q(sv,z)
\]
when $zv=0$ and the column into $p$, row out of $q$, and scalar
$s$ from $p$ to $q$ are allowed. All other supports in that proof
arise by concatenation. For $p=p_i$ and $q=q_i$, every symbol of the form used
in a record therefore has two representations
\[
 T_{p_i}(u v_A,(c/u)z_B)=T_{q_i}(u^2 v_A,(c/u^2)z_B).
\]
More generally $T_{p_i}(v,z)=T_{q_i}(uv,z/u)$ provided $zv=0$
and $z/u$ is legal out of $q_i$. The path $p_i\to q_i$
realizes the scalar $u$. This is why one coordinate of each of
the two types suffices, even when the two root sources have
the same underlying vertex.

Such symbols are additive in the column for fixed $z$ annihilating
both summands, and in the row for fixed $v$ annihilated by both
summands, with the same support and division conditions on each.
For instance write the first summand's commutator on $q_i$.
It acts on the second column into $p_i$ by $I+v_1z$ on the base.
This fixes $v_2$ since $zv_2=0$. Expanding the commutator of the
sum now proves the column identity. The inverse action on rows
proves the row identity.

For distinct flattened positions $A,B,C$ of respective types $i,j,l$,
$r\in S'_{ij}$ and $f\in (I'_{3k})_{jl}$, the required transfer is
\begin{equation}\label{eq:sparse-shift}
 T_{p_j}(u r v_A,(f/u)z_C)
   = T_{p_i}(u v_A,(rf/u)z_C).
\end{equation}
Both sides are equal by transfer to
\[
            T_{q_j}(u^2r v_A,(f/u^2)z_C).
\]
Use $u$ from $p_j$ to $q_j$ on the left and $ur$ from $p_i$
to $q_j$ on the right. If $i\ne j$, omit the first $k$ units
of a path from $i$ to $j$ and append $2k$ units from $j$ to
$q_j$. If $i=j$ the direct edge from $p_i$ to $q_i$ permits $ur$
even for constant terms of $r$. The column into $p_j$ is legal since
$uS'_{hi}S'_{ij}\subseteq u S'_{hj}$ in every incoming type $h$.
The row out of $q_j$ is legal
by the ideal calculation for $fz_C$, and $z_C v_A=0$.

For fixed $g$ the records satisfy the three scalar Steinberg
relations on relative coefficients. Additivity was just checked.
Write the conjugating record on
$q_i$ and the other on its original auxiliary. With distinct auxiliary coordinates,
conjugation of the second record by the first acts on its column by the first record's matrix and on
its row by the inverse on the right. This follows one letter at a
time by the relations, extending the column and row by zeros.
The matrix of the first record is $I+c v_Az_B$, acting trivially
on auxiliary coordinates. Commuting roots therefore fix one
another's vectors. For a consecutive pair $AB,BC$ with coefficients
$c,f$, conjugation adds $u c v_A$ to the second column. By additivity
and \eqref{eq:sparse-shift} the extra factor is $L^g_{AC}(cf)$,
giving the third relation.

Finally check the running updates, starting from any $g$. A
same-root update fixes both defining vectors and commuting-root
updates leave the opposite pair of defining vectors unchanged.
For clarity, consider the interchange $AB,BC$ to
$BC,AB,AC$, putting the correction last. A step on $AB$ replaces
$v_B$ by $v_B+r v_A$, while a step on $BC$ replaces $z_B$ by
$z_B-s z_C$. Both leave $v_A,z_C$ fixed. This computation
takes place after flattening, so $cs=sc$ in $\mathbb Z[t]$.
For the consecutive components $(r,r+c)$ and $(s,s+f)$ the two
records before and after interchange, suppressing the common
initial superscript, are
\begin{align*}
 &L_{AB}(c)L_{BC}(f)L_{AC}(rf),\\
 &L_{BC}(f)L_{AB}(c)L_{AC}(-sc)L_{AC}(rf+cs+cf).
\end{align*}
Indeed the first extra factor uses the update of the column by
$u r v_A$ and \eqref{eq:sparse-shift}. In the other direction
$z_B$ changes by $-s z_C$ and the correction root has its two
vectors unchanged by the preceding updates. The formulas agree by
the fixed-$g$ relations, and the running matrices agree at the end.
Inverse pairs also give inverse records. Hence any word trivial in
$\operatorname{St}_5(D'_{3k})$ gives a trivial recorded word.

For our lifted word the first entries are zero, so the running matrix
starting at $I$ stays $I$. Each component record then equals its
scalar letter by the third Steinberg relation. The two roots of
\eqref{eq:sparse-split} are now scalar roots through the coordinate
$(2,v)$, so their commutator equals the original letter, again by
that relation. This gives a finite contraction by the
presentation, since a polynomial entry in a path ideal is a sum
of signed monomials in that same ideal and multiplication
concatenates the supports. This completes the contraction.\hfill$\square$
\section{Contraction with a matrix of weights}
\label{sec:weighted}

This section supplies a version of the metric argument in
Section~\ref{sec:volodin} for a growing set of coordinates. The
input is an algebraic contraction using a prescribed set of allowed
degrees. All estimates for the output will be independent of the
size of the matrix and of the length of that contraction.

Let $I_0$ be a finite coordinate set with positive integers $d_{ij}$
satisfying $d_{il}\le d_{ij}+d_{jl}$, including when $i=l$.
A matrix is supported if its $(i,j)$ entry is divisible by
$t^{d_{ij}}$. The supported matrices are closed under addition
and multiplication. A supported move uses supported elementary
letters in the sense of Section~\ref{sec:sparse}.
Let $O\subset I_0$ be a nonempty set of bounded size, with a
distinguished coordinate $o\in O$. Assume
\begin{equation}\label{eq:w-hub}
 d_{ii}=d_{io}+d_{oi}\quad(i\notin O),\qquad
 d_{ij}=d_{oo}\quad(i,j\in O).
\end{equation}
Here and below $d_{oo}$ is a positive return length.

Take a matrix $E$ with strictly positive real entries and put
\[
 \|M\|_E=\max_{i,j}\frac{\|M_{ij}\|}{E_{ij}},
 \qquad \|f\|=\sum_b |f_b|\alpha^b,\qquad 0<\alpha<1 .
\]
Keep $\alpha$ fixed. Consider a sequence of such data with a uniform constant $C$, and
integers $\lambda\to\infty$, satisfying
\begin{align}
 &E^2\le C E,\qquad \operatorname{tr} E\le C,\qquad
 E_{ij}\ge1\quad(i,j\in O),\label{eq:w-weight}\\
 &\min d_{ij}\ge4\lambda,\qquad
 \max_{i,j}\frac{\alpha^{d_{ij}}}{E_{ij}}\le\eta^4,\qquad
 \eta=\alpha^\lambda .\label{eq:w-depth}
\end{align}
All matrix inequalities are entrywise. In particular
$\|AB\|_E\le C\|A\|_E\|B\|_E$. We use three copies $0,p,q$ of each coordinate, with
heights $0,1,2$ respectively. The new $p_i,q_i$ in this
section are fresh coordinates for every $i\in I_0$. When applying
the theorem, $I_0$ already includes all the auxiliary coordinates
of Proposition~\ref{prop:sparse}. None of those coordinates
serves as a new auxiliary here.
Denote the coordinate of copy $a$ over $i$ by $a_i$, identifying
$0_i$ with $i$. Extend the weights by
\begin{equation}\label{eq:w-extension}
 E^+_{a_i,b_j}=E_{ij}
   +\mathbf1\{i=j,\ \operatorname{height}(a)>
                           \operatorname{height}(b)\}.
\end{equation}
Write $F=E^+$ here and let $H$ be the strict-height summand.
The square of the repeated $E$ part has blocks $3E^2$.
Each mixed product is bounded blockwise by $3E$ and $H^2\le H$.
Consequently
\[
 F^2\le K F,\qquad K=3C+7,\qquad
 \operatorname{tr} F=3\operatorname{tr}E .
\]
The strict-height summand supplies weight at least one for
$p_j\to j$ and $q_j\to p_j$ without adding any diagonal weight.

\begin{theorem}\label{thm:weighted}
Suppose $W$ is a supported word of signed monomial letters, with
matrix identity, algebraically contractible by supported moves on
$I_0$. Suppose its prefix matrices $P$ satisfy
$\varepsilon=\max_P\|P-I\|_E\to0$.
Under \eqref{eq:w-hub}--\eqref{eq:w-depth} it contracts by level
$\lambda$ moves on the three copies. Each prefix matrix $U$ at any
stage satisfies
\[
 \|U-I\|_{E^+}=O(\varepsilon+\eta).
\]
The same assertion holds for suffix matrices.
\end{theorem}

The sufficiency of a positive return through the distinguished
coordinate in \eqref{eq:w-hub} explains our use of asymmetric
lengths. For the graph of Proposition~\ref{prop:sparse}, this
condition holds with $O$ the copies of $o$. Indeed each original
edge $i\to j$ has a shortest path back passing through $o$,
by the hypothesis on its return paths. Every original vertex
has a shortest nonempty return passing through $o$ by the other
return hypothesis. Each newly inserted vertex subdividing a single
edge has the same property, since its return traverses the whole
edge and a shortest path back. This includes edges incident to $o$.
When all exits from a vertex are moved to the end of a common
directed chain, every return through an interior vertex of the
chain traverses its initial vertex and conversely. The property is
therefore preserved. Repeating types as coordinates gives
\eqref{eq:w-hub}.

\subsection{Uniform bounds for the elementary manipulations}

Put $\delta=\eta^3$. A word is small if every prefix matrix
differs from identity by $O(\eta)$ in $F$-norm. We measure
columns and rows as matrices in the indicated positions. For
$\|L-I\|_F=b$ and $Kb<1$, the geometric series gives
\[
 \|L^{-1}-I\|_F\le\frac{b}{1-Kb},\quad
 \|L^{-1}v\|_F\le\frac{\|v\|_F}{1-Kb},\quad
 \|zL\|_F\le(1+Kb)\|z\|_F.
\]
Only differences from $I$ enter these inequalities. In particular
no bound on $\|I\|_F$ is needed. Subwords, inverses and products
of a bounded number of small words remain small.

Use lists of $T_{p_j}(v,z)$ and their literal inverses, allowing
$j$ to vary. The vectors lie on the base, $zv=0$, and
\begin{equation}\label{eq:w-vectors}
 t^{2\lambda}\mid v,\qquad t^{2\lambda}\mid z,\qquad
 \|v\|_F,\ \|z\|_F=O(\eta^2).
\end{equation}
These conditions persist under $(v,z)\mapsto(gv,zg^{-1})$
for a base matrix $g$ with polynomial inverse and
$\|g-I\|_E=O(\eta)$. The constants may depend on the fixed
weight bounds but are independent of the sizes and lengths.

For clarity, to bound a collection of letters in a calculation take
the matrix sum of their unsigned monomials, evaluated at $\alpha$.
If this matrix is at most $aE^+$ with $Ka<1$, the difference of
every prefix from identity is majorized in absolute value at
$\alpha$ by $\sum_{l\ge1}(aE^+)^l$. This follows by expansion,
retaining even products with the wrong order of indices in the
majorant. An interchange of a column and a row on distinct
auxiliaries generates corrections majorized by the product of their
two unsigned matrices in the composable order. The same estimate
applies when one shear acts on a row or column. These bounds apply
before collecting equal letters and cancelling opposite signs.
Thus the bounded calculations of Lemma~\ref{lem:vol-transfer}
are small under the corresponding matrix bounds.

For the slide in Lemma~\ref{lem:vol-slide}, temporarily rewrite
each symbol in the first list as
\[
 T_{p_j}(v,z)
   =T_{q_j}(t^{-\lambda}v,t^\lambda z).
\]
This uses just the transfer with $x_{q_j p_j}(t^\lambda)$.
Its norm is at most $\eta$, and the new column and row have norms
$O(\eta)$ and $O(\eta^3)$ since both copies have the same weights
towards and from the base. Their degrees are at least $\lambda$.
This temporary representation need not satisfy \eqref{eq:w-vectors}.

The second list uses only the base and the $p_j$'s. Pass the
first list through it from right to left. At a prefix with matrix
$L$ of the second list the transported column and row are
$L^{-1}t^{-\lambda}v$ and $t^\lambda zL$. Their bounds follow
from the displayed inequalities. No power of $t$ below $\lambda$
can be created. At each step collect the entries before proceeding.
The intermediate scalar interchanges are controlled by the
unsigned matrix estimate above. At the end $L$ acts only on
the base, say by $g$. The vectors are then exactly
$t^{-\lambda}g^{-1}v$ and $t^\lambda zg$. Reverse the single
transfer to return to $p_j$, now with vectors $g^{-1}v,zg$
satisfying \eqref{eq:w-vectors}. This also works for literal
inverses. Only one commutator is in transit at a time. The
untouched and completed pieces have the subword bounds from
Lemma~\ref{lem:vol-slide}. Thus every slide is a homotopy by
level-$\lambda$ moves with a uniform smallness bound.

\subsection{Rounding with the prescribed support}

Suppose $M$ is a real supported polynomial matrix on the base with
$\det(I+M)=1$ and $\|M\|_E\le2\delta$. We construct an integral list
$D$ of the preceding form with
\begin{equation}\label{eq:w-round}
 |D|-I\ \text{supported},\qquad
 \big\||D|^{-1}(I+M)-I\big\|_E<\delta/4 ,
\end{equation}
where $|D|$ denotes its matrix on the base. At completed
commutators we will have prefix error $O(\delta)$, and
at all prefixes error $O(\eta)$.

First $\|\operatorname{tr}M\|=O(\delta^2)$ by the formal identity
$\operatorname{tr}\log(I+M)=\log\det(I+M)=0$, since
\[
 \|\operatorname{tr}M^j\|\le C^{j-1}(2\delta)^j\operatorname{tr}E .
\]
The estimate is also a bound on the absolutely convergent series
at the chosen weight. Round all entries except $(o,o)$
coefficientwise and impose trace zero there. The individual
rounding errors are at most $\eta^4 E_{ij}/(1-\alpha)$.
The remaining error at $(o,o)$ has norm
$O(\delta^2+\eta^4\operatorname{tr} E)$ and $E_{oo}\ge1$.
Support is preserved since $d_{oo}\le d_{ii}$ by
\eqref{eq:w-hub} and the triangle inequality. The resulting
integral polynomial matrix $N$ satisfies
$\|N-M\|_E=o(\delta)$.

Expand the off-diagonal entries and all diagonal entries other
than $(o,o)$ into signed monomials without cancellation. An
off-diagonal monomial $\tau e_{ij}$ with
$\tau=\sigma t^h$, $\sigma\in\{1,-1\}$, is implemented exactly by
\[
 T_{p_j}(t^{h-2\lambda} e_i,\sigma t^{2\lambda} e_j^{\mathsf T}).
\]
The column norm is at most $\eta^{-2}\alpha^{d_{ij}}/E_{ij}
\le\eta^2$, and the row norm at most $\eta^2$ since
$F_{p_j,j}\ge1$. This is also the exact list for a single letter.

For a diagonal monomial $\tau=\sigma t^h$ at $i\ne o$ the intended
linear term is $\tau(e_{ii}-e_{oo})$. Put
\[
 a=\begin{cases}d_{io}&i\notin O,\\2\lambda&i\in O,\end{cases}
 \quad v=t^a(e_i+e_o),\qquad
 z=\sigma t^{h-a}(e_i^{\mathsf T}-e_o^{\mathsf T}).
\]
For $i\notin O$ we have $a=d_{io}$ and $h-a\ge d_{oi}$.
Thus the entries at $i$ obey \eqref{eq:w-vectors} on the
auxiliary $p_o$ by \eqref{eq:w-depth}. At $o$ both weights are
at least one. For $i\in O$ all four weights are at least one
and both exponents are at least $2\lambda$.
In either case $zv=0$. Moreover $h\ge\max(d_{io},d_{oi})$
by \eqref{eq:w-hub}. We can therefore follow $T_{p_o}(v,z)$
by the exact lists for $x_{io}(\tau)$ and $x_{oi}(-\tau)$.
The resulting block on $i,o$ is
\begin{equation}\label{eq:w-block}
 \begin{pmatrix}1+\tau&-\tau\\ \tau&1-\tau\end{pmatrix}
 \begin{pmatrix}1&\tau\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\-\tau&1\end{pmatrix}
 =
 \begin{pmatrix}1+\tau-\tau^3&\tau^2\\
                  \tau^2-\tau^3&1-\tau+\tau^2\end{pmatrix}.
\end{equation}
All entries in the error from the desired linear term
are now divisible by $\tau^2$.

Write $|f|_\alpha=\|f\|$ and use the same notation entrywise for
polynomial matrices, without dividing by the weights. For all the
completed blocks $I+L_\nu$ just described, including the single
commutators for off-diagonal entries, write $N_\nu$ for the intended
linear terms. Then
\begin{equation}\label{eq:w-major}
 \sum_\nu |N_\nu|_\alpha\le C_1\delta E,\qquad
 \sum_\nu |L_\nu-N_\nu|_\alpha\le C_2\eta^4\delta E .
\end{equation}
Indeed the total $|\tau|_\alpha$ on a fixed diagonal coordinate $i$
is at most $3\delta E_{ii}$. Their sum over all $i$ is at most
$3\delta\operatorname{tr}E$, controlling the $oo$ entry.
For each such monomial
\[
 |\tau|_\alpha\le\eta^4\min(1,E_{io},E_{oi}).
\]
For example the sum of the $io$ errors is at most
$3\delta E_{ii}\eta^4 E_{io}\le3C\delta\eta^4 E_{io}$.
Use the corresponding bound for $oi$ with an extra factor of two.
For the $ii$ errors use $|\tau|_\alpha\le\eta^4$ on a spare
factor of $\tau$, and for $oo$ sum over $i$ and use $E_{oo}\ge1$.
This proves \eqref{eq:w-major} uniformly in the number of monomials.

Concatenate the blocks. By \eqref{eq:w-major}, geometric expansion
with the common matrix majorant gives $O(\delta)$ at every block
boundary and
\[
 \big\||D|-I-N\big\|_E=O(\eta^4\delta+\delta^2).
\]
Within a block, at most three commutators intervene. At their
boundaries the additional error is $O(\eta^4)$ by the vector
bounds, and within a commutator it is $O(\eta)$. Each completed
block is supported in its difference from identity, so
\eqref{eq:w-round} follows. Whenever a supported perturbation of
identity has polynomial inverse, its inverse has the same support
in the difference from identity, by the formal geometric series.

\begin{proof}[Proof of Theorem~\ref{thm:weighted}]
Apply the comparison of approximations in
Section~\ref{sec:volodin} to each supported word in the algebraic
contraction. For precision, take the validity condition
\eqref{eq:vol-valid} in $E$-norm and require that each increment
list be obtained by the preceding construction, be empty, or be
the exact list for one elementary letter. All supported monomial
steps have norm at most $\eta^4=o(\delta)$, so a valid
approximation can be continued by \eqref{eq:w-round}, with error
less than $\delta/4$. To hold an approximation fixed through
the at most five letters of a move, first choose it with error
less than $\delta/4$ up to their common start, exactly as in
Section~\ref{sec:volodin}. The additional error is $o(\delta)$
by the uniform product estimate for this bounded number of
letters. Thus the error stays below $\delta$ on both sides. The
common final matrix permits the same continuation. The relative matrix to be
rounded is supported in its difference from identity at every step,
by the support assertion for products and inverses.

The transition lists $W_i^{AB}$ of Section~\ref{sec:volodin}
have the bounds required for sliding. Indeed, writing $P_i(st)$
for the common real prefix matrix at the comparison parameter,
\[
 H_i^{AB}=\big((Q_i^A)^{-1}P_i(st)\big)
              \big((Q_i^B)^{-1}P_i(st)\big)^{-1}.
\]
The validity condition and the inverse estimate give
$\|H_i^{AB}-I\|_E=O(\delta)$ independently of $P_i(st)$.
Within a step
the increment lists and their conjugates have uniformly small
prefixes by the rounding estimates. The same is true for inverse
lists. The vector conditions \eqref{eq:w-vectors} hold for every
conjugated pair. The three-approximation homotopy of
Lemma~\ref{lem:vol-three} and the invariance under a change of
partition therefore apply in $E^+$-norm. The induction replaces
an initial segment while preserving its endpoint matrix exactly.
The remaining increments start at their own $H_j^{AC}$ at every
depth. This prevents an accumulation of constants in the recursion. At a supported word move
the exact lists reduce to their original letters by one interchange per commutator,
commuting the correction if necessary and freely cancelling.
The prefixes stay small. We reduce the two signs separately.
We do not need the exact list for a negative letter to be the
literal inverse of the list for a positive one.
The argument of \eqref{eq:vol-peel} over this bounded portion
proves invariance of the lifted loop under the move.
All letters in the homotopies have degree at least $\lambda$,
by \eqref{eq:w-vectors}, the explicit transfers, and the fact
that the remaining corrections only multiply parameters.

Finally the original prefix condition persists under $t\mapsto st$
for $0\le s\le1$. This gives
$\|Q_i^A-I\|_E=O(\varepsilon+\delta)$ on the original word.
The telescoping argument of Section~\ref{sec:volodin} now has bound
$O(\varepsilon+\eta)$ throughout. The lift of the empty word is
empty, proving the assertion. Every word in the contraction has
identity matrix, so inversion converts the prefix and suffix bounds
into one another.
\end{proof}

\subsection{A source of weights}
For example, on vertex types let $B$ be a nonnegative real
matrix dominating the weights $\beta^h$ of the individual edges of
a strongly connected timed graph, for fixed $\alpha<\beta<1$.
Suppose $\rho(B)<1$ and the trace of
\[
 E_0=\sum_{j\ge1}\frac{B^j}{(j+1)^2}
\]
is uniformly bounded. Then $E_0^2\le C E_0$ with an absolute $C$,
by splitting the convolution of coefficients at its midpoint.
A shortest nonempty path of length $d_{ij}$ uses at most $d_{ij}$
edges. Thus $(E_0)_{ij}\ge\beta^{d_{ij}}/(d_{ij}+1)^2$.
If $m=\min_{i,j}d_{ij}\to\infty$, then
\[
 \max_{i,j}\frac{\alpha^{d_{ij}}}{(E_0)_{ij}}
 \le\sup_{n\ge m}(n+1)^2(\alpha/\beta)^n\to0.
\]
In fact we may take $\lambda=\lfloor c m\rfloor$ for any
sufficiently small fixed $c>0$ with $4c<1$ and
$\alpha^{4c}>\alpha/\beta$. This verifies \eqref{eq:w-depth}.
The strict gap is used uniformly in the family. Add $1$ at the hub
diagonal, which preserves the two bounds up to constant factors
by expanding the square, then duplicate rows and columns for a
bounded number of copies of each type. This again preserves the
bounds up to constant factors and gives \eqref{eq:w-weight} on
the coordinate set. The extra weights in \eqref{eq:w-extension}
are needed only during the metric contraction.
\section{A common polynomial bound for the two contractions}
\label{sec:weights-application}

We now connect the estimates for a normalized positive loop with
the two contraction arguments. We use the conventions of
Section~\ref{sec:sparse-path} for taking absolute values and
coefficientwise maxima. In particular every entry of a maximum is a
polynomial when the collection is finite.

\begin{proposition}\label{prop:weights-application}
Suppose a family of positive loops, indexed by $M\to\infty$, has
both total multipliers equal to identity. Let
\[
 \Delta=\max_s A_s+\sum_s |E_s-I|
\]
where $A_s$ are its successive graph matrices and $E_s$ its
individual multipliers on either side. Suppose for some fixed
$\alpha_0>1/p$ with $\alpha_0<1$ and $c>0$,
\begin{equation}\label{eq:app-trace}
 \operatorname{tr}(\Delta(\alpha_0)^j)\le e^{-cMj}
 \quad(j\ge1).
\end{equation}
Then $\rho(\Delta(\alpha_0))\le e^{-cM}$ by the trace formula
in Section~\ref{sec:sparse-path}. After conjugating the
presentations and adjoining blank coordinates,
both multiplier words contract separately by elementary moves.
Here the left word is in reverse chronological order and the right
word in chronological order. There is one nonnegative integral
polynomial matrix $B$ bounding, coefficientwise, all of the following
on the same enlarged set of coordinates.
\begin{enumerate}
\item the successive graph matrices of the conjugated loop,
\item the unsigned individual shear parameters in matrix positions
in both words and throughout the two contractions,
\item the absolute deviations from identity of all prefix and suffix
matrices in both contractions, including the original words, and
of their inverses.
\end{enumerate}
The minimum degree of $B$ tends to infinity. For any fixed
$1/p<\zeta<\alpha_0$ the construction can be made so that for
strictly positive real matrices $E^+$ and a uniform constant $C$,
\begin{equation}\label{eq:app-final}
 B(\zeta)\le o(1)E^+,\qquad (E^+)^2\le C E^+,\qquad
 \operatorname{tr}E^+\le C.
\end{equation}
\end{proposition}

For the inert loops of Proposition~\ref{prop:path-sparse}, the
hypotheses follow after Proposition~\ref{prop:stabilizer-normalize}
by the normalization estimates in Section~\ref{sec:sparse-path}.
The argument below uses no bound on the number of vertices.
In particular one cannot assume $d^2\alpha^k\to0$ for the
matrix size $d$ and the available level $k$ in Theorem~\ref{thm:volodin}.
The role of that theorem is to develop the comparison of
approximations used by Theorem~\ref{thm:weighted}. For the
application we use Proposition~\ref{prop:sparse} and
Theorem~\ref{thm:weighted} together.

\begin{proof}
Choose fixed constants with
\[
 \tfrac1p<\zeta<\alpha<\beta<\gamma
      <1/\nu'<1/\nu<1/\mu<\alpha_0 .
\]
Choose $0<\epsilon<1/4$ so small that
$\gamma^{1-2\epsilon}<1/\nu'$.

\paragraph{Moving the vertex times.}
Write $T=\Delta(\alpha_0)$ and let $\mathbf 1$ be the column of
ones. By \eqref{eq:app-trace},
\[
 h=(I-e^{cM/2}T)^{-1}\mathbf1>0,\qquad
 Th\le e^{-cM/2}h.
\]
Round $\log_\mu h_i$ to a nearest integer $l_i$. Change the
duration of every occurrence of an edge or shear of length $d$
from $i$ to $j$ to $d+l_i-l_j$. Let $\Delta_1$ denote $\Delta$
with these changes. Since $1/\mu<\alpha_0$, rounding costs at
most a factor $\mu$ in the row estimate
\[
 \sum_j(\Delta_1(1/\mu))_{ij}
     \le \mu\sum_j T_{ij}h_j/h_i\le\mu e^{-cM/2}.
\]
Every nonzero monomial of $\Delta_1$ therefore has degree at least
$c_1 M$ for a fixed $c_1>0$ and all sufficiently large $M$.
In particular all the new durations are positive integers. The
change is conjugation of polynomial matrices by the diagonal
Laurent matrix with entries $t^{l_i}$. At every positive evaluation
point it preserves traces of powers and the spectral radius.

In a bi-infinite timed path move each occurrence of vertex $i$
from time $s$ to time $s-l_i$, retaining the edge names. Positivity
of the new durations preserves the order of all consecutive
vertices. This is a shift conjugacy with inverse moving those
vertices back. For each finite graph the shifts of times and the
old and new durations are bounded, so both rules are local.
Grouping consecutive edges deletes a vertex, and the new lengths
of the two edges add to the new length of the grouped edge.
Thus the conjugacies intertwine the positive moves in both
directions, including the final identifications. The loop is
conjugated without changing its multiplier identities.

\paragraph{Encoding the possible shears.}
Regard $\Delta_1$ as a timed multigraph on its coordinate set $V_0$,
using separate edges for all multiplicities. Choose a sufficiently
small fixed $\theta>0$, set $m=\lfloor\theta M\rfloor$, and require
\[
 4m\le c_1 M,\qquad 2m\le\epsilon c_1 M,\qquad
 m\log\nu\le cM/4 .
\]
Use an alphabet of size $b=\lceil\nu^m\rceil$.
At each vertex encode its outgoing edges of length $n$ by
prefix-free words of length $q(n)=\lfloor n/m\rfloor$.
Such words exist by the Kraft inequality since the sum over
the outgoing edges is bounded by
\[
 \sum_n b^{-q(n)}
 \le \nu^m\sum_n\nu^{-n}
 \le \nu^m\mu e^{-cM/2}<1 ,
\]
where the sums include multiplicities. Equivalently choose
codewords in order of increasing length, omitting all descendants
of previous choices.

Use a separate tree of proper prefixes at each vertex, identifying
its root with the vertex. End the last edge of each codeword at
the originally prescribed target. Give all but the last edges
duration $m$ and the last edge duration $m+n-mq(n)$. This defines
a graph $H$ with edge lengths in $[m,2m)$ and at most $b$ edges
out of each vertex. In particular it has no self-edges, and each
coded path has an intermediate vertex different from its two
endpoints. The tree is used only to prescribe allowed degrees in
a contraction. We retain the original timed loop on $V_0$,
with all other coordinates blank.

Write $H(z)$ for the counting matrix evaluated at $z$. Its
maximum row sum at $1/\nu'$ tends to zero. Also
\begin{equation}\label{eq:app-tree}
 \sum_{j\ge1}\operatorname{tr}(H(1/\nu')^j)=o(1).
\end{equation}
Indeed every closed walk visits a root. Mark its start, rotate
to the last root at or before that start, and record the resulting
rooted walk of the original multigraph and the marked offset
on its first codeword. This is injective since each full codeword
uniquely specifies its original edge, including parallel choices.
For total duration $D$ there are at most $D$ choices of offset.
Since $D(1/\nu')^D\le C_1(1/\mu)^D$ uniformly, the left side is
bounded by $C_1\sum_{s\ge1}\operatorname{tr}(\Delta_1(1/\mu)^s)$,
which tends to zero by diagonal similarity, monotonicity and
\eqref{eq:app-trace}.

\paragraph{Adding the auxiliary vertices.}
For each vertex $i$ of $H$ admitting a return, let $g_i$ be the
least positive duration of a return. We have $g_i\ge c_1 M$ since
a closed walk contains a full coded edge after rotation. For each
remaining vertex choose an integer $g_i\ge c_1 M$ so large that
the sum of $(1/\nu')^{g_i}$ over all those vertices is at most
$e^{-M}$. This is possible since each graph is finite. By
\eqref{eq:app-tree} and the choice of $\epsilon$,
\[
 \sum_i\gamma^{(1-2\epsilon)g_i}\le
 \sum_i(1/\nu')^{g_i}=o(1).
\]
Use the arms of Proposition~\ref{prop:sparse} with
\[
 h_i^-=\lfloor\epsilon g_i\rfloor,\qquad
 h_i^+=\lfloor(1-2\epsilon)g_i\rfloor,\qquad
 k=\lfloor m/8\rfloor.
\]
All the arm lengths and tree edge lengths are at least $6k$
for large $M$. In a closed walk of duration $D$ containing an
edge $i\to j$ of $H$, the edge has length at most $\epsilon D$,
and $h_j^-+h_i^+\le(1-\epsilon)D$ since $g_i,g_j\le D$.
This verifies the reverse path requirement, and the nonempty
return requirement follows directly from $h_i^-+h_i^+\le g_i$.

Adjoin the arms and the vertex $o$ and, for this estimate only,
already include the loop of duration $3k$ at $o$. Let $L$ be
this counting matrix evaluated at $\gamma$. Its maximum row sum
$\sigma$ tends to zero. Indeed the outgoing edges at $o$ have
total weight at most
$\gamma^{3k}+\gamma^{-1}\sum_i\gamma^{(1-2\epsilon)g_i}$,
and the other rows gain only their one edge to $o$.
The sum of the traces of all positive powers of $L$ is $o(1)$.
For walks avoiding $o$ this follows from \eqref{eq:app-tree}.
For walks of $s$ edges visiting $o$, rotate the start to $o$,
with at most $s$ possible offsets. Their contribution is at most
$s(L^s)_{oo}\le s\sigma^s$, summable with sum tending to zero.

Now form $G,G^*$ exactly as in Proposition~\ref{prop:sparse},
leaving the loop at $o$ unsubdivided until the final replacement
of outgoing edges. Write $F(z)$ for the counting matrix of $G^*$
on types. The graph is strongly connected since all the vertices
of $H$ have both arms, and all new vertices lie on the paths
realizing these edges or the other transitions. We have
\begin{equation}\label{eq:app-final-graph}
 \sum_{j\ge1}\operatorname{tr}(F(\gamma)^j)=o(1),
 \qquad \rho(F(\gamma))<1 .
\end{equation}
To see this, each edge counted in $L$ has been replaced by a
path of the same duration of at most six edges. Sharing the first
two edges among all exits from a vertex does not affect the
bijection between complete traversals and the old transitions.
Every closed walk still visits an old vertex. Rotating to the
last such vertex at or before the start as in
\eqref{eq:app-tree} costs at most six choices. This proves the
trace bound. For a finite nonnegative irreducible matrix the
spectral radius is strictly less than one if the series of
traces of its positive powers converges, by Perron--Frobenius
on multiples of its period.

\paragraph{The two contractions.}
Choose $E$ by the last construction of Section~\ref{sec:weighted}
from the type matrix
\[
 E_0=\sum_{s\ge1}\frac{F(\beta)^s}{(s+1)^2}.
\]
Thus we add one to its hub diagonal and take the prescribed copies
of types in Proposition~\ref{prop:sparse}. By
\eqref{eq:app-final-graph} this obeys \eqref{eq:w-weight}.
Every edge of $G^*$ has length at least $k$, so
\eqref{eq:w-depth} holds for some $\lambda\to\infty$.
The shortest-path condition \eqref{eq:w-hub} was verified for
this graph in Section~\ref{sec:weighted}.

For the comparison with the original words, each nonempty path
of the graph of $\Delta_1$ gives a distinct path of $G^*$ with
the same endpoints and duration. Indeed it is uniquely read off
from the successive complete traversals and codewords between
visits to $V_0$. A path of $s$ edges in $G^*$ has duration at
least $ks$. Consequently on $V_0$,
\begin{equation}\label{eq:app-major}
 \sum_{j\ge1}\Delta_1(\alpha)^j
 \le \left(\sup_{s\ge1}(s+1)^2(\alpha/\beta)^{ks}\right) E_0
 \le o(1)E_0.
\end{equation}
The comparison remains true with the right side replaced by
$o(1)E$ after extending the left side by zeros. In particular it
bounds the original graph matrices at $\alpha$. Expanding any
consecutive product of multipliers on one side, the absolute
deviation from identity, with absolute values taken on polynomial
coefficients before evaluation at $\alpha$, is bounded by the
left side of \eqref{eq:app-major}. The same estimate applies to
inverse products. Indeed $\Delta_1$ includes the sum of all the
unsigned shears, so expansion of its powers allows all ordered
choices of the individual terms.

Each letter in either word is supported by its coded path in
$H$, including the required intermediate vertex. Apply
Proposition~\ref{prop:sparse} to the two identity words separately.
They use the same $G^*$ and the same copies. The preceding prefix
estimates permit Theorem~\ref{thm:weighted} for both words with
the same $E^+$. Thus throughout both contractions every prefix
or suffix has deviation from identity of $E^+$-norm $o(1)$,
uniformly. This holds also for inverses by the geometric estimate
and for individual shears by taking the quotient of successive
prefixes. All these estimates use the weight $\alpha$.

Take $B$ to be the coefficientwise maximum of the finite collection
of unsigned matrices in the assertion. Every term has degree at
least $\lambda$ for large $M$, by the original degree bound and
the level of the two contractions. For a uniform sequence
$\delta_M\to0$, the coefficient of $t^d$ in $B_{ij}$ is at most
$\delta_M\alpha^{-d} E^+_{ij}$, since this bound holds individually
before taking the maximum. Hence
\[
 B(\zeta)\le\frac{\delta_M}{1-\zeta/\alpha} E^+ .
\]
Together with \eqref{eq:w-extension} this proves
\eqref{eq:app-final}, independently of the size of the finite
collection.
\end{proof}
\section{Removing one-way connectors}
\label{sec:balanced}
Throughout we assume the entropy and periodic-orbit conditions of
Section~\ref{sec:compatible} on the graphs under consideration.
For the role of components in conjugacy of reducible systems
compare \cite{KRred}. Here we need to preserve the class of a
specified automorphism. Adding one-way connectors does not change entropy or periodic
point counts. As before, $c_Y(v)=1$ means triviality for every
embedding of $Y$.

Let $Y$ have two disjoint subgraphs with edge shifts $Y_A,Y_B$ and a
finite set of extra directed paths, called connectors, from the first
to the second. Each connector has positive length and private interior
vertices. There are no other edges. Thus a point outside the two
subshifts uses exactly one connector. Assume the two unit-time
adjacency matrices have disjoint nonzero spectra over $\mathbb C$.
In this subsection $A,B$ denote these unit-time matrices. We can
work with essential graphs for the two subshifts. Indeed, any path
outside their essential parts that occurs next to a connector can be
absorbed into the connector. The extra segments have bounded length,
since they cannot traverse a cycle. This recoding preserves time and
the nonzero spectra.

\begin{lemma}\label{lem:bal-wall}
Suppose $v$ is an automorphism of $Y$ equal to the identity on both
$Y_A$ and $Y_B$. Then $v$ is inert. After adding finitely many
connectors and extending $v$ by the identity on points using those
connectors, the extension is a product of involutory inert
automorphisms fixing both subshifts pointwise. In particular $c_Y(v)=1$
under the hypotheses above.
\end{lemma}

\begin{proof}
We first factor the extension by a table argument. Its inertness
and then that of $v$ will follow from bounded edits and restriction.
We describe $v$ by a finite table. A rectangle specifies one connector
and finite incident words on its left and right. Outside these words
the two tails vary independently. Its type $(i,j,n)$ records the
outer vertices in the two unit graphs and the total length of the
specified word, including the connector. Positions are taken relative
to the connector, allowing all translates. A table pairs two partitions
of the once-crossing paths modulo translation into such rectangles,
matching types. It acts by replacing the specified word, anchored
at the same left endpoint in time, keeping both tails unchanged.
In particular the position of the connector itself can change.

To obtain a table for $v$, fix sufficiently long words on both sides of
each source connector. Since $v$ fixes both subshifts, it is the identity
at every position whose coding window lies wholly in either component.
If the two fixed words are longer than twice a coding radius, the
entire possible change takes place strictly inside the specified word
and is determined there. The image has one connector since $v$ is a
bijection fixing the two subshifts. Each source rectangle therefore
maps onto a rectangle with the same outer vertices and total length,
with arbitrary tails retained. The image rectangles form a partition.

A split of a rectangle extends either its left or its right word by one
edge, taking all possible choices. Each finite rectangular partition
of a connector cylinder is obtained by iterated splits. Indeed, if no
member spans the entire left side in the sense of specifying zero
left edges, split left. Otherwise every member has a positive number
of right edges, unless the partition is trivial. A member specifying
no left edges and one specifying no right edges would intersect.
Split right in this second case. The recursion terminates by the
finite bound on specified lengths. When an incident edge is forced
we retain its formal specification, so that a split with just one
child is allowed.

Use column vectors indexed by pairs of vertices and set
\[
 P=A\otimes I,\qquad Q=I\otimes B^{\mathsf T}.
\]
A left split of a leaf of type $t^n e_{ij}$ replaces it by the
multiset $t^{n+1}P e_{ij}$, and a right split uses $Q$.
Take the source expansion counts minus the target counts for the two
kinds of splits, as polynomial vectors $s_L,s_R$ indexed by the
parent types. The root multisets agree, and so do the terminal leaf
multisets. Consequently
\[
 (I-tP)s_L+(I-tQ)s_R=0.
\]
The commuting matrices $I-tP,I-tQ$ have coprime determinants in
$\mathbb Q[t]$ by the spectral hypothesis. It follows that
\[
 w=(I-tQ)^{-1}s_L=-(I-tP)^{-1}s_R
\]
is a polynomial vector over $\mathbb Q$, because its denominators
divide both determinants. Its coefficients are integral by the
formal geometric series. Its constant term is zero.

For a new connector of type $t^n e_{ij}$ the identity has a table
obtained by splitting left then right on every child on one side,
and right then left on the other. The specified words at the ends of
the two procedures are identical. The contribution to the difference
of counts is
\[
 \big((I-tQ)t^n e_{ij},\;-(I-tP)t^n e_{ij}\big).
\]
The reversed table gives the negative. Add one connector for each
unit of absolute coefficient of $w$, with the sign chosen to cancel
the displayed differences. The extended table now has the same
number of left splits and the same number of right splits of every
type on both sides.

Such a table is a product of permutations of disjoint rectangles of
equal type. To see this, start at the roots and proceed by increasing
total length. At each length the currently matched rectangles of a
given type have the same counts of leaves to stop, to split left,
and to split right. Permute the target rectangles of that type so
the three choices agree on matched rectangles. This permits matching
the children by their identical added edges. Throughout, matched
rectangles have the same absolute left endpoint. A left split
decreases both matched start times by one and a right split leaves both
unchanged. Thus the last permutation of equal-type leaves realizes
the desired table with its prescribed timing.

Every permutation used here is a product of transpositions of
equal-type rectangles. Each transposition is a bounded edit in
the sense of Section~\ref{sec:compatible}. On a bi-infinite path
there is at most one applicable interval, since its connector
is unique and the rectangles are disjoint modulo translation.
The replacement has the same length and outer vertices. Its
connector may move, but the new rectangle selects exactly the
same interval, with the opposite replacement. Both tests are local
since the specified word contains the connector. Thus each
transposition is an inert involution fixing the two subshifts.

The extension of $v$ by the identity on points using the added
connectors therefore belongs to $\mathcal J$ of the enlarged graph.
In the unit-edge line graph mark the vertex corresponding to
the first unit edge of each added connector. Every point visiting
a mark is fixed, so the map and its inverse split at the marks.
Deleting them gives the original shift. Lemma~\ref{lift} proves
inertness of $v$, and \eqref{eq:bal-cut} gives $c_Y(v)=1$.
When there are no added connectors the factorization itself
proves both assertions.
\end{proof}

\begin{lemma}\label{lem:bal-restrict}
In the same situation let $D$ be either component, and suppose
$g$ preserves the two components, acts inertly on $D$, and
fixes the other component pointwise. Then $g$ is inert and
\[
 c_Y(g)=1\quad\Longleftrightarrow\quad c_D(g|_D)=1 .
\]
\end{lemma}
\begin{proof}
Take the inert cutoff $h$ of $g|_D$ from
Section~\ref{sec:compatible} for $D\subset Y$. It fixes the other
component pointwise and represents $e_{Y,D}([g|_D])$. The residual
$gh^{-1}$ fixes both components pointwise. Lemma~\ref{lem:bal-wall}
shows that it is inert and its image is trivial for every embedding.
Thus $g$ is inert. For every embedding $\iota$ of $Y$,
\[
 c_{Y,\iota}(g)=c_{Y,\iota}(h)=c_{D,\iota|_D}(g|_D).
\]
Every embedding of $D$ extends to $Y$, proving the equivalence in
both orientations of the connectors.
\end{proof}

\section{Positive realizations of two elementary contractions}
\label{sec:two-sided}
The distinction between paths over the nonnegative integers
and over the integers is central here. Compare the descriptions
of the respective fundamental groups in
\cite[Theorems 8.2.1--8.2.2]{BS} and \cite{WagTri,WagInt,Ep}.
For the Markov partition space see also \cite{Wag87,Badoian}.
We prove the local path comparison we need directly.

In this section we use the quotient by $\mathcal J$. In particular
a relabeling of parallel edges of the same duration has zero class,
since it is a product of transpositions. These are inert by
Lemma~\ref{lem:stabilizer-action}. Equivalently, in the unit
subdivision the difference between two private vertices at the
same offset is killed by refinement back to their common source.
We compare conjugacies
between two timed graphs modulo such errors and their conjugates.
Precisely, two conjugacies are equivalent if their difference
on the target belongs to $\mathcal J$ there. This is an equivalence
compatible with composition and inversion, by naturality of the
dimension representation. Any one admissible signed move gives a
well-defined equivalence class, since choices of edges and names
differ by relabelings at its ends.

\subsection{Relations between positive paths}
Call a move forward if it groups, with multiplier $I+t^a e_{ij}$.
A forward row word on strictly upper triangular roots has a total
left multiplier $L$, in reverse chronological order. Column words
give right multipliers $R$ in chronological order. We allow different
orders of the vertices for the two triangularity conditions.

\begin{lemma}\label{lem:positive-apex}
Consider forward paths from a common graph $A$ with fixed
unitriangular totals $L,R$, each on strictly upper triangular roots
as just specified. Suppose
\[
 A \ \ge\ (L-I)+(R-I)
\]
coefficientwise. Every such formal path can be realized, and all
give equivalent conjugacies to the graph $I-L(I-A)R$.
\end{lemma}
\begin{proof}
Every pivot consumed is counted in the bound, since all products
are nonnegative. We may always take separate copies from the
initial supply. Consider a row grouping with pivot $a:i\to j$ and a column
grouping with pivot $b:k\to l$. Use distinct edge copies, even if
the endpoints and lengths agree. In either order the resulting
edge list consists of the following words, subject to composability.
\begin{itemize}
\item All original single edges except $a,b$.
\item $ax$ for $x\ne b$ and $yb$ for $y\ne a$, with $x,y$ old edges.
\item $ab$ once if $j=k$, and $axb$ for every old edge $x:j\to k$.
\end{itemize}
Indeed the row grouping deletes the boundary following $a$ and
the column grouping the one preceding $b$. The two boundaries
coincide in $ab$, and $axb$ requires two deletions. A pivot cannot
follow itself since its endpoints are different. This proves the
interchange on paths and on unused edges, with durations given
by sums. Empty successor or predecessor lists are allowed.

Two commuting row roots can be interchanged, since neither pivot
can follow the other. For distinct $i,j,k$, with $p,q$ denoting local monomials,
the equality
\[
 x_{ij}(p)x_{jk}(q)=x_{jk}(q)x_{ik}(pq)x_{ij}(p)
\]
is implemented by grouping $q$ first and then $p$ on the left,
and $p$ first, then the new $pq$, then $q$ on the right.
In both cases occurrences of $pq$ are grouped with their
successor and isolated pivots with their successors. This statement
includes the empty list of successors. All lists can again be
identified by their words. The column relations follow by reflection.

These interchanges suffice to equate positive triangular words
of the same total. For rows in matrix product order, move all
factors of smallest source index to the right. A correction
created in passing such a factor also has that smallest source
and may be placed on the right of the crossed factor. To see
termination, process the factors with larger source from left
to right, keeping a single block of smallest-source factors
on the right of the processed part. Then induct on the remaining
indices. In decreasing source order the product has no cross terms,
so the list is unique up to permutations within a source. Transpose
for columns. At every new word the supply bound is valid by the
same expansion of the unchanged totals. In the relation using
$pq$ we can use the new edge in place of a reserved copy by the
relabeling convention. This proves the lemma.
\end{proof}

Write $A$ for the initial matrix of the normalized loop,
$U_s,V_s$ for the accumulated left and right multipliers, and
$A_s=I-U_s(I-A)V_s$. Suppose that both words contract by
the signed moves of Section~\ref{sec:volodin}. Add isolated vertices
to the initial graph to accommodate all coordinates. Let $B$ be
a nonnegative polynomial matrix of zero constant term bounding
each of the following coefficientwise.
\begin{enumerate}
\item The $A_s$ and the unsigned deviations of individual letters,
including all letters in the contractions.
\item The absolute deviations from identity of all partial left
and right multipliers in the contractions, including the original
words.
\end{enumerate}
For left multipliers the partial products are suffixes in matrix
order. In this section we call a matrix bounded if it is majorized
by a fixed polynomial in $B$ with nonnegative integer coefficients
and zero constant term. Fixed means independent of all input sizes.
We allow a small enlargement of $B$ for spectral separation.

Use three copies $L,O,R$ of each coordinate, with $O$ the original.
Set
\[
 E=\begin{pmatrix}-I\\I\\0\end{pmatrix},
 \quad F=\begin{pmatrix}0&I&-I\end{pmatrix},
 \quad \widehat U=I+E(U-I)F,\quad FE=I.
\]
This is a multiplicative lift. Each lifted letter consists of
four commuting signed pivots. For a counting matrix $Z$ put
$\mathcal H(Z)=(Z)_{a,b\in\{L,O,R\}}$, with every block equal.
Then $F\mathcal H(Z)=0=\mathcal H(Z)E$.
For either original or contracted words, also when the two sides
are interleaved arbitrarily, the graph at a completed step is
\begin{equation}\label{eq:bal-complete}
 I-\widehat U(I-\mathcal H(Z))\widehat V
       =\mathcal H(Z)+E(I-UV)F .
\end{equation}

\begin{lemma}\label{lem:lift-contract}
Put $P(B)=50B+2500B^2$. If $Z\ge P(B)$, the lifted loop at
$\mathcal H(Z)$ can be performed and belongs to $\mathcal J$.
For each lifted step perform the positive pivots first, and then
undo the positive pivots for the negative entries starting from
the other end.
\end{lemma}
\begin{proof}
The two positive paths from the ends of a step meet at the same
matrix because the four pivots commute. Each starts from
\eqref{eq:bal-complete}, where the signed perturbation in any
block is bounded in absolute value by $2B+B^2$. The positive
pivots needed in a step are bounded in every block by $B$.
These observations already give realizability.

We can move all row steps past all column steps and then use the
two contractions, if every one of the resulting local word changes
gives equivalent conjugacies. For a row relation we traverse the compared
words in reverse matrix order. For a column relation we traverse
them in matrix order. In either case both endpoints agree, and
every completed vertex uses a left suffix and a right prefix
covered by the bound on $B$. Consider one change, taking the common
initial graph as reference. This graph has the form
\eqref{eq:bal-complete}. The two expanded paths together use a
bounded number of letters. On each side separately the roots
are strictly triangular in some order, since a single relation uses
only one root, a commuting pair, or the three roots $ij,jk,ik$
on distinct indices. Order entire triples of copies according to
such an order on indices. For a row-column interchange there is only
one original root on each side. Let $(L_a,R_a)$ be the pairs of
relative products along both paths, including at all interior
vertices of lifted steps. Thus the pairs start at $(I,I)$ and the
two final pairs coincide. We compare the two paths by completing
their intermediate vertices to one common graph using only
forward moves.

Treat the two sides separately. For the row side let $S$ be
the sum of the unsigned elementary deviations of the expanded
row pivots in both paths of this one change. Then $S^3=0$.
Indeed a directed walk in its support projects to a walk in the
original roots, and the root sets just listed admit no three-edge
walk. The same observation holds separately on the column side.
It can fail for the union of the two sides.

By expanding the row inverses, $|L_a^{-1}-I|\le S+S^2$.
Set $L_*=I+S+2S^2$. The identities
\[
 (I+S+2S^2)(I-S-S^2)=I,\qquad
 (I+S+2S^2)(I+S+S^2)=I+2S+4S^2
\]
give $I\le L_*L_a^{-1}\le I+2S+4S^2$ coefficientwise.
Use the column sum in the same formula to define $R_*$,
obtaining the corresponding bounds for $R_a^{-1}R_*$.
Each relative total is nonnegative unitriangular, with only
positive degrees off the diagonal. It is therefore a product of
forward letters by the decreasing source order above.

Each path has at most five original letters. A lifted letter
contributes at most $B$ in each block. Thus each block of $S$
is at most $10B$, and each block of $S^2$ is at most $300B^2$.
Both relative totals together need at most $40B+2400B^2$ per
block in Lemma~\ref{lem:positive-apex}. Every vertex of the
diagram is reached from a completed step by at most four forward
pivots, reading from the appropriate end of the lifted
step. Each pivot consumes at most $B$ in a block and adds only
nonnegative terms. Hence every block there dominates
\[
 Z-6B-B^2\ \ge\ 40B+2400B^2.
\]

Choose the two forward completions with these relative totals at
each vertex, using identical completions at common endpoints.
For an edge in its forward orientation there are now two paths
from its source to the common graph, directly by completion or
by the edge and the completion from its target. The products
agree on each side by cancellation of the relative factors.
Lemma~\ref{lem:positive-apex} makes the two conjugacies equivalent.
Inversion gives the same comparison for reverse traversal.
The common end paths cancel. This verifies a local word change,
uniformly in the contraction length. The empty loop gives the
identity class, as claimed.
\end{proof}

\subsection{Recovering the original action}

We now specify which copies of edges to group and how to identify
the lists at the two ends of each lifted step in the \emph{original}
loop. Our object is to recover the action on $A$ by restriction.
It is inert by Lemma~\ref{lem:stabilizer-action}, since the
normalized left multiplier is the identity.
Write $B_0$ for the bound supplied by Proposition~\ref{prop:weights-application}. Let $D_1,D_2$ dominate $3B_0$ and have nonzero unit-time spectra
disjoint from one another and from that of $A$. We may take
$D_i=3B_0+s_i t^{n_i}I$ with arbitrarily large $n_i$ and positive
integer $s_i$ bounded independently of its own $n_i$ once all
earlier choices have been made.
Indeed the reciprocals of the nonzero eigenvalues are the zeros
of the timed determinant $\det(I-D_i(t))$ by elimination of the
private subdivision vertices. Each forbidden nonzero root excludes
at most $d$ choices of $s_i$ for a $d$-by-$d$ matrix, since
the determinant is a degree-$d$ polynomial in $s_i$ with nonzero
leading coefficient. Thus if $r_i$ roots have already been
forbidden, try $1\le s_i\le 1+d r_i$. Choose the two matrices
successively. The bound for $s_2$ may depend on $n_1$. In particular if $B_0(\zeta)\le o(1)W$ for a strictly
positive real matrix $W$ and $0<\zeta<1$, we can enlarge $B_0$ by
these two extra terms while retaining this estimate and its lower
degree bound. At stage $i$ choose $n_i$ so that
$(1+d r_i)\zeta^{n_i}\le M^{-1}\min_j W_{jj}$ and $n_i\ge M$,
where $M$ indexes the family. The $D_i$ are then bounded in our convention. Hereafter
write $B=B_0+s_1t^{n_1}I+s_2t^{n_2}I$ for this enlarged bound. Thus $D_i\le3B$ while all original $A_s$ and pivots remain bounded above by $B_0$.

Put $G=P(B)$. At each completed step take the unmarked part of
the graph to have matrix
\[
 C_s=\begin{pmatrix}
 D_1&D_1-A_s&G+A_s-A\\
 0&A_s&D_2-A_s\\
 0&0&D_2
 \end{pmatrix},\qquad C=C_0.
\]
In particular the three strict upper blocks each dominate every
pivot in the original path. Direct multiplication gives
\[
 (I-C)E=E(I-A),\qquad F(I-C)=(I-A)F,
 \qquad I-C_s=\widehat U_s(I-C)\widehat V_s .
\]

We make the remaining edges into paths with one marked interior
vertex, specifying a factorization
\begin{equation}\label{eq:marked-factor}
 \mathcal H(Z)-C=MN,\qquad
 \widehat U_s M\ge0,\qquad N\widehat V_s\ge0
\end{equation}
for all $s$, with strictly positive edge lengths. Here $Z\ge P(B)$
will still be bounded. The two factors are rectangular matrices
of edges into and out of the marked vertices.

For each single term $t^d e_i e_j^{\mathsf T}$ of $C$, counted
with multiplicity, use three fresh marked vertices. Here $i,j$ are
indices in the tripled set, with underlying indices $i',j'$.
Choose $0<a<d$, possible since the least degree of $B$ tends to
infinity. Let $u$ be the column with three identical blocks
$(I+B)e_{i'}$ and $v$ the row with three blocks
$e_{j'}^{\mathsf T}(I+B)$. The relevant three columns of $M$ and
rows of $N$ are
\[
 t^a(u+\xi_l e_i),\qquad t^{d-a}(v+\theta_l e_j^{\mathsf T}),
 \qquad
 \xi=(1,-1,0),\quad\theta=(-1,0,1),\quad 1\le l\le3.
\]
Indeed $\widehat U_s u=u$ and $v\widehat V_s=v$, and these
vectors dominate $|\widehat U_s e_i|$ and
$|e_j^{\mathsf T}\widehat V_s|$ respectively. The contribution to
$MN$ is
\[
 t^d(3uv-e_i e_j^{\mathsf T}).
\]
Summing over $C$ therefore gives $\mathcal H(Z)-C$ for
\[
 Z=3(I+B)\left(\sum_{a,b}C_{ab}\right)(I+B),\qquad
 \sum_{a,b}C_{ab}=2D_1+2D_2+G-A\ge G .
\]
The sum is over the nine blocks. Thus $Z$ is bounded and
$Z\ge G=P(B)$. This proves \eqref{eq:marked-factor} and
supplies all the pivots needed in Lemma~\ref{lem:lift-contract}.

At step $s$ we now have the graph with blocks
\[
 \begin{pmatrix}
 C_s&\widehat U_s M\\ N\widehat V_s&0
 \end{pmatrix}.
\]
Collapsing each two-edge passage through a marked vertex to an
edge, retaining the ordered pair of leg names, their common
mark and the length of the first leg, gives
exactly \eqref{eq:bal-complete}. These are conjugate unit-time
presentations since the decomposition of every such passage is
specified by its name. The offset in that edge and the recorded
first length determine the leg and the offset within that leg.
Perform each lifted step from its two ends
as in Lemma~\ref{lem:lift-contract}, using only unmarked pivots.
On the $O,O$ block use the prescribed ordinary grouping at the
end where it is forward. All other pivots are in the three strict
upper blocks, so their supplies are available. The two paths meet also before collapse. To see this, subtract
the displayed adjacency from identity. At step $s$ the result is
\[
 \begin{pmatrix}\widehat U_s&0\\0&I\end{pmatrix}
 \begin{pmatrix}I-C&-M\\-N&I\end{pmatrix}
 \begin{pmatrix}\widehat V_s&0\\0&I\end{pmatrix}.
\]
The signed pivots of one step commute, so applying the positive
part from the first end gives the same matrix as applying the
inverse of the negative part from the second end. Thus the intermediate lists can be
identified preserving the marked vertices. The groupings in the
strict upper blocks change no diagonal edge lists, by triangularity.
The identifications can therefore respect the prescribed ordinary
action on $O$ and the unchanged names on $L,R$. Relabelings in
the original loop can be included in these identifications.
They may also be implemented separately on the unmarked $O,O$
edges, fixing all other edges. This covers a loop consisting
solely of relabelings.

A forward grouping with an unmarked pivot in this larger graph
collapses to the ordinary forward grouping with the same pivot.
For example if a successor is the first leg of a marked passage,
the resulting longer first leg is still followed by any second
leg of that same mark. The analogous statement holds for columns.
This proves compatibility with collapse also for inverse moves.
Consequently the resulting loop is in $\mathcal J$ by
Lemma~\ref{lem:lift-contract}. Before collapse it splits in both
directions at the marked vertices, preserving their times and labels.
Indeed no grouping crosses any such vertex and inverse groupings
act inside single edges. This splitting is a property of the
chosen representative of the whole loop. The individual involutions
in its factorization need not respect any of the marks.

The cut-free restriction acts by the prescribed automorphism
$g$ on $A$ and fixes both outer shifts pointwise. It preserves
the subsystem on $O,R$ in both directions. Grouping respects
the nondecreasing layer order, and opening a path with both ends
in $O,R$ cannot introduce a visit to $L$. Write $g_{OR}$ for
this restriction and $g_C$ for the entire cut-free restriction.
Lemma~\ref{lem:bal-restrict} gives inertness first for $g_{OR}$
and then for $g_C$, using $O,R$ as a single subsystem in the
second application. Its nonzero spectrum is the union of the two
nonzero spectra by triangularity. The outer subsystem $L$ has
disjoint nonzero spectrum by construction.

The lifted loop has trivial class. Apply \eqref{eq:bal-cut}
at the marks and then use the same two connector comparisons
in reverse order to obtain
\begin{equation}\label{eq:recovery-final}
 c_C(g_C)=1\quad\Longrightarrow\quad
 c_{OR}(g_{OR})=1\quad\Longrightarrow\quad c_A(g)=1 .
\end{equation}
The first assertion follows from the marked restriction. We verify
the embedding hypotheses of Section~\ref{sec:compatible} below.

\section{Conclusion for a prime alphabet}
\begin{proof}[Proof of Theorem~\ref{thm:full}]
Fix $f\in\mathcal I(X)$. Apply Theorem~\ref{main} and
Proposition~\ref{polynomial-surgery}. There are a fixed $N$
and, for arbitrarily large $M$, an inert action $g_M$ on
$Y_M\subset X_N$. With the actual inclusions we have
\begin{equation}\label{eq:starting-class}
 [f]=e_{X,X_N}\big(e_{X_N,Y_M}([g_M])\big)
     =e_{X,Y_M}([g_M]).
\end{equation}
Indeed the two adjustments use only products of inert involutions,
and both adjusted maps split at the indicated higher block vertices.
Thus \eqref{eq:compatible-restrict} applies twice, followed by the
nested restriction identity. No independence of embedding of $X_N$
is required.

The word count is bounded uniformly by $C_0\lambda_0^n$ for some
$\lambda_0<p$, using the fixed mixing graph of $X_N$.
The systems $Y_M$ have no points of period at most $M$, and their
window lengths and both coding radii are polynomially bounded.
Use Proposition~\ref{prop:path-sparse}, then
Proposition~\ref{prop:stabilizer-normalize} and the estimates at the
end of Section~\ref{sec:sparse-path}. We obtain a loop representing
$g_M$, with identity totals on both sides and satisfying
\eqref{eq:app-trace} for some $\alpha_0>1/p$. Fix
$1/p<\zeta<\alpha_0$. Use Proposition~\ref{prop:weights-application}.
The change of vertex times merely conjugates the action.
In Section~\ref{sec:two-sided} use its bound $B$ with $W=E^+$,
including the spectral perturbations chosen there.
For the matrix $Z$ constructed in \eqref{eq:marked-factor},
\[
 Z(\zeta)\le a_M E^+,\qquad a_M\longrightarrow0.
\]
Indeed every fixed polynomial in $B$ with zero constant term
satisfies such an estimate by \eqref{eq:app-final}. The minimum
duration of an edge of $\mathcal H(Z)$ tends to infinity by the
same polynomial bound.

Put $T=\mathcal H(Z)(\zeta)$. Since every block of $T^j$ is
$3^{j-1}Z(\zeta)^j$, we have
\[
 \sum_{j\ge1}\operatorname{tr}(T^j)
 \le\sum_{j\ge1}3^j a_M^j C^{j-1}\operatorname{tr}(E^+)
 =o(1).
\]
Every point fixed by the $n$th shift power can be recorded by a
closed walk of duration $n$ and an offset less than $n$ in its
first edge. Writing $P_n$ for the number of such points
on the collapsed graph, we get, for large $M$ and every $n\ge1$,
\[
 P_n \le n[t^n]\sum_{j\ge1}\operatorname{tr}
       \big(\mathcal H(Z)(t)^j\big)
 \le n\zeta^{-n}\sum_{j\ge1}\operatorname{tr}(T^j)
 \le n\zeta^{-n}.
\]
The same estimate holds for every
subsystem and for all additions of one-way connectors used in
Section~\ref{sec:balanced}, which add no periodic points.
The graph with marked passages is conjugate to the collapsed one.
The minimum period tends to infinity on all these systems. For
large $n$ one has
\[
 n\zeta^{-n}<p^n-\sum_{j=1}^{\lfloor n/2\rfloor}p^j ,
\]
since $p\zeta>1$. The right side is a lower bound on the number
of points of least period $n$ in $X$. This verifies orbit-count
dominance simultaneously for every $n$ once $M$ is large.
The entropies are at most $\log(1/\zeta)<\log p$ by the
spectral radius formula for periodic point counts on a shift
of finite type. These are all the embedding hypotheses of
Section~\ref{sec:compatible}.

By Lemma~\ref{lem:lift-contract} the lifted action belongs to
$\mathcal J$. The marked and connector restrictions give
\eqref{eq:recovery-final}, hence $c_{Y_M}(g_M)=1$. Taking the
original embedding in \eqref{eq:starting-class} gives $[f]=1$.
Since the contractions and all the changes of graphs are finite,
this is membership in the algebraic subgroup generated by
involutions. We have proved $\mathcal I(X)=\mathcal J(X)=\mathcal T(X)$.
The prime-alphabet calculation in the introduction now gives
$G=\langle\sigma\rangle\times\mathcal J(X)$.
\end{proof}

\clearpage
\phantomsection

\end{document}